\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,textwidth=151mm,textheight=234mm,headheight=15pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,enumitem,fancyhdr,xcolor,needspace}
\usepackage[bookmarksnumbered=true]{hyperref}
\definecolor{ink}{RGB}{26,57,77}
\definecolor{link}{RGB}{14,89,104}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={colorings of prime fields and Rado's boundedness conjecture},
 pdfsubject={Polynomial relations and monochromatic solutions of linear equations}}
\setlist{nosep,leftmargin=*}
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\newcommand{\ee}{\mathrm e}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\htp}{\operatorname{ht}}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\hZ}{\widehat{\mathbb Z}}
\newcommand{\one}{\mathbf 1}
\newcommand{\qtd}{\Q/\Z}
\newcommand{\Tf}{\mathcal F}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\U}{\mathcal U}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Colorings of prime fields and\\[4pt] Rado's boundedness conjecture}\\[10pt]
Anonymous\\[2pt]
23 December 2026
\end{center}
\begin{abstract}

We prove the following two results.

1. Fix a number $r$ of colors. Suppose that $\lambda \in \F_p^\times$ and
that there is an $r$-coloring of $\F_p$ with no monochromatic solution to
$x + y = \lambda z$ other than $x = y = z = 0$. Then $P(\lambda) = 0$ for
some $P \in \Z[t]$ with degree and coefficients of size $O_r(1)$ and
$P(0)P(1)P(2) \neq 0$. Conversely, if $\lambda \neq 1, 2$ is a root of such
a polynomial, then $O_r(1)$ colors suffice to avoid such solutions.

2. Rado's boundedness conjecture fails for four variables. That is, for
every $r$ there is an equation $a_1x_1 + a_2x_2 + a_3x_3 + a_4x_4 = 0$ with
nonzero integer coefficients which does not satisfy Rado's condition, but
for which every $r$-coloring of $\N$ has a monochromatic solution. By a
theorem of Fox and Kleitman, four is the least possible number of variables.

Both results are deduced from a coloring theorem for compact abelian
groups.

\end{abstract}

\section{Introduction}

An \(r\)-coloring is a map into \([r]=\{1,\ldots,r\}\).
We write \(\N=\{1,2,\ldots\}\).

\subsection{The equation in a prime field}
For \(P(t)=\sum_{j=0}^d a_jt^j\in\Z[t]\) of degree \(d\), put
\[
 \htp(P)=\max\{d,|a_0|,\ldots,|a_d|\}.
\]
Call \(P\) admissible if \(P(0)P(1)P(2)\ne0\). For
\(\lambda\in\F_p^\times\) write
\[
 H_p(\lambda)=\min\{\htp(P):P\text{ admissible},\
                                P(\lambda)=0\text{ in }\F_p\}.
\]
The constant polynomial \(p\) is allowed. Including the degree in the
height is essential, as \(1+t+\cdots+t^{p-2}\) vanishes at every element other than one in the multiplicative
group.

\begin{mainthm}[Prime fields]\label{thm:finite}
Consider the equation
\begin{equation}\label{eq:prime}
                      x+y=\lambda z\qquad(x,y,z\in\F_p).
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt]
\item For every \(r\) there are \(C_r\) and \(c_r>0\) such that
if \(H_p(\lambda)>C_r\), then every \(r\)-coloring of \(\F_p\)
gives at least \(c_rp^2\) ordered monochromatic solutions of
\eqref{eq:prime} with nonzero, pairwise distinct entries.
\item If \(\lambda\notin\{1,2\}\) and \(H_p(\lambda)\le H\), then
there is a coloring of \(\F_p\) with at most \(\exp(O(H^2))\)
colors for which the only monochromatic solution is \((0,0,0)\).
\end{enumerate}
\end{mainthm}

Thus along any sequence \(p\to\infty\), a bounded number of colors
suffices for all sufficiently large \(p\) if and only if the heights are
bounded. Indeed, bounded admissible height excludes \(1,2\) for large
\(p\). Taking a finite product gives a single admissible polynomial
vanishing at all sufficiently late multipliers. Away from \(1,2\)
one can use any nonzero polynomial by removing its factors \(t,t-1,t-2\).

For fixed \(r\) there are only \(O_r(1)\) exceptional multipliers.
For \(\lambda\ne1,2\) no nonempty subsum of \(1,1,-\lambda\) vanishes.
Since (i) gives solutions in units, it disproves the prime-modulus case
of the Fox--Kleitman conjecture \cite[Conjecture~5]{FK} in three variables.
See \cite[Problem~21]{Green} for this formulation and \cite{WP} for
a counterexample modulo \(p^2\).

\subsection{An equation in four positive integers}
A homogeneous linear equation with integer coefficients is
\emph{\(r\)-regular} if every \(r\)-coloring of \(\N\) gives a
monochromatic solution. Its degree of regularity is the supremum of
such \(r\), with value infinity for a partition regular equation.
Rado \cite{Rado} asked whether the finite degrees are bounded in terms of the
number of variables. Fox and Kleitman \cite[Theorem~2]{FK} proved
boundedness in three variables. A construction in 24 variables was
given in the work contributed by Alweiss \cite{Alweiss}.

\begin{mainthm}[Four variables]\label{thm:four}
For \(k\ge4\) put \(h=k!\), \(d=h^2+1\), \(e=h-d\).
For the explicit integers \(q=q_k\), \(b=b_k\) of
Section~\ref{sec:params}, the equations
\begin{equation}\label{eq:four}
        qd(n_1+n_2)+qe\,n_3+(bd-qe)n_4=0
\end{equation}
are never partition regular. For each fixed \(r\) and all sufficiently
large \(k\), every \(r\)-coloring of \(\N\) gives a monochromatic
solution in pairwise distinct positive integers.
One can also take \(q<d^2\) and all coefficients of absolute value
less than \(5d^3\).
\end{mainthm}

Thus four is the smallest possible number of variables.
The failure of partition regularity is elementary. In both constructions
\(3q<b<4q\), and the sole negative coefficient is smaller in absolute
value than each positive coefficient. Take a prime larger than the sum
of the absolute values of the coefficients and color an integer by its
first nonzero digit from the units end in that base. Dividing a
monochromatic solution by the lowest power of the prime present and
reducing modulo the prime would give a nonempty vanishing subsum.

\subsection{How the two problems are related}
The compact model of \eqref{eq:prime} replaces multiplication by
\(\lambda\) by an automorphism \(T\) acting on characters as multiplication
by an indeterminate \(t\). This model captures the large Fourier
coefficients of a coloring whenever \(\lambda\) avoids short polynomial
relations. We shall prove that a finite measurable coloring of this
model gives a positive probability of a monochromatic triple
\(x+y=Tz\).

To see the relevance of the same model to \eqref{eq:four}, first
identify the last two variables. Their coefficients add to \(bd\),
so the resulting multiplier is \(-b/q\). If instead the fourth variable
is set to zero, the multiplier is \(-e/d\). These two operations suggest
seeking a configuration
\begin{equation}\label{eq:picture}
 (x,u),\quad(y,v),\quad(z,w),\quad(z,0),
 \qquad x+y=T_1z,\quad u+v=T_2w
\end{equation}
on a product of two compact groups. The fourth point lies on a null
slice when the second group is nontrivial. What we can force, and what
suffices, is that the same color occurs in positive measure arbitrarily
close to zero on the fibre over \(z\).

Two divisibilities explain the form of the argument over the integers.
Under the coprimalities in \eqref{eq:coeff}, reduction of
\eqref{eq:four} modulo \(q\) and modulo \(d\), respectively, gives
\(q\mid n_4\) and \(n_3\equiv n_4\pmod d\).
We deal with the first by comparing the coloring on several powers
of \(q\). For the second we retain the joint distribution of the color
classes on a common residue throughout the Fourier limit.
The repeated first coordinate in \eqref{eq:picture} will preserve this
residue when we vary the fourth point.

The shift identity, the use of local relative cohomology for sums
and the Fourier analysis with growing coefficients build on
\cite{Alweiss}. We give the requisite arguments here.
In Sections~\ref{sec:models}--\ref{sec:select} a common translation
of several centres allows us to impose all endpoint conditions at
once. In the product problem these include avoiding a finite set
of frequencies revealed only by the third point. Section~\ref{sec:fourier}
proves Theorem~\ref{thm:finite} and Sections~\ref{sec:params}--\ref{sec:small}
prove Theorem~\ref{thm:four}.

\section{Two compact coloring theorems}\label{sec:models}

Throughout the paper Haar measure on a compact group has mass one.
We write \(\T=\R/\Z\), \(\ee(u)=\exp(2\pi i u)\) and
\(\widehat f(\xi)=\int f(x)\ee(-\xi(x))\dd x\).
A \emph{compact system} will mean a pair
\[
 X=\widehat M=\Hom(M,\T),\qquad (Tx)(\xi)=x(t\xi),
\]
where \(M\) is a countable vector space over \(\Q(t)\), with the
discrete topology. In particular \(X\) is compact metrizable and
\(T,T-\id\) are automorphisms. We allow the zero space. If \(x,y\)
are independent Haar points then \(x,y,T^{-1}(x+y)\) are pairwise
independent and Haar distributed.

\begin{theorem}\label{thm:closed}
Every finite closed cover of a compact system \((X,T)\) has a
member whose interior contains \(x,y,z\) with \(x+y=Tz\).
In every finite measurable coloring of \(X\) the probability that
\(x,y,T^{-1}(x+y)\) are monochromatic is positive.
\end{theorem}

\begin{theorem}[A condition on one fibre]\label{thm:fibre}
Let \((X,S),(U,T)\) be compact systems and \(\chi\) a finite
Borel coloring of \(X\times U\). Put
\(z=S^{-1}(x+y)\), \(w=T^{-1}(u+v)\).
For some color \(c\), a positive measure of independent Haar choices
of \(x,y,u,v\) satisfy
\begin{equation}\label{eq:fibre}
 \chi(x,u)=\chi(y,v)=\chi(z,w)=c,\qquad
 0\in\supp\big(\one_{\{\chi(z,\cdot)=c\}}\dd u\big).
\end{equation}
\end{theorem}

The support condition means that in every neighbourhood of zero
a positive measure of \(u'\) satisfy \(\chi(z,u')=c\).
We may assume all the systems are nontrivial by adjoining an
independent factor and pulling back the coloring or cover. The
conclusions descend by projection, which is open and preserves Haar
measure.

The following observation turns a triple of points in supports into a
positive measure of triples.

\begin{lemma}\label{lem:fill}
Let \((X,T)\) be a compact system, let \(E\subset X\) be measurable and
suppose that \(b,c'\in X\) satisfy \(Tc'-b\in I\), where
\(I=\inter\supp(\one_E\dd x)\). If \(N,N'\) are sufficiently small
neighbourhoods of \(b,c'\), and \(F\subset N\), \(F'\subset N'\) have
positive measure, then \(Tz-y\in E\) for a positive measure of
\((y,z)\in F\times F'\).
\end{lemma}

\begin{proof}
Choose \(N,N'\) so that \(Tz-y\in I\) for all \(y\in N\), \(z\in N'\).
The image of Haar measure on \(F\times F'\) under \((y,z)\mapsto Tz-y\)
has a continuous density, by \(L^2\) translation continuity. It has
positive mass, all of it on \(I\), so the density is positive on a
nonempty open subset of \(I\). This subset meets \(E\) in positive
measure.
\end{proof}

\subsection{A selection lemma}
In the first application a point will carry the set of all colors
of closed sets containing it. In the second it will carry possible
weak limits of horizontal sections. We need to control a finite list
of large Fourier coefficients of each of two such limits.

\begin{lemma}[Selection]\label{lem:select}
Let \((U,T)\) be a nontrivial compact system. Let \(P\) be a compact
metric space and let \(C(u)\subset P\) be nonempty compact sets
whose graph is closed in \(U\times P\). For each \(p\in C(0)\)
let \(A_p\) be a closed neighbourhood of \(p\) in \(P\) and \(\Sigma_p\)
a closed subset of \(U\) containing every \(u\) with
\(C(u)\cap\inter A_p\ne\varnothing\).

Let \(\Omega\) be countable. For each \(p\in C(0)\) and \(q\in P\)
let \(D_p(q),E_p(q)\subset\Omega\) have cardinalities bounded in
terms of \(p\). Suppose that for each \(\xi\in\Omega\) the set
\(\{q:\xi\in D_p(q)\}\) is open and its closure misses \(p\).
Then there are \(p\in C(0)\), \(a,b,c'\in U\) and \(q,\ell\in P\)
such that
\begin{align}
 a+b&=Tc',\qquad a\in\inter \Sigma_p,\label{eq:selone}\\
 q&\in C(b)\cap\inter A_p,\qquad
 \ell\in C(c')\cap\inter A_p,\qquad
 D_p(q)\cap E_p(\ell)=\varnothing.\label{eq:seltwo}
\end{align}
\end{lemma}

The asymmetry in the hypotheses is useful. In the proof we choose
\(\ell\) first, and only then test the other section against
\(E_p(\ell)\). We defer the proof to Section~\ref{sec:select}.

\begin{proof}[Proof of Theorem~\ref{thm:closed} from Lemma~\ref{lem:select}]
Replace each member \(E_c\) of the cover by the closure of its
interior. These still cover \(X\), as the union of the interiors is
dense and the cover is finite. For this new cover take \(P=[r]\)
discrete, \(C(u)=\{c:u\in E_c\}\), \(A_c=\{c\}\), \(\Sigma_c=E_c\)
and all the frequency sets empty. The lemma gives \(a+b=Tc'\) with
\(a\in\inter E_c\) and \(b,c'\in E_c\). Moving \(b,c'\) slightly
into the interior, we keep \(Tc'-b\) in the interior too.

For a measurable partition into \(A_c\), apply this assertion to
\(E_c=\supp(\one_{A_c}\dd x)\). These sets cover \(X\) since Haar measure
has full support. We get \(c\) and \(b,c'\in E_c\) with
\(Tc'-b\in\inter E_c\). Every neighbourhood of \(b\) or \(c'\) meets
\(A_c\) in positive measure, so Lemma~\ref{lem:fill} with \(E=A_c\)
gives a positive measure of \((y,z)\in A_c^2\) with \(Tz-y\in A_c\).
Finally \((y,z)\mapsto(Tz-y,y)\) preserves Haar measure.
\end{proof}

\subsection{Horizontal sections and their large Fourier coefficients}
\begin{proof}[Proof of Theorem~\ref{thm:fibre} from Lemma~\ref{lem:select}]
Suppose there are \(r\) colors. Retain \((x,u)\) only if its color
occurs in positive measure arbitrarily close to zero on the fibre
over \(x\). This is a measurable rule, by testing a countable basis
of neighbourhoods. Write \(f_u=(f_{u,c})_{c\le r}\) for the indicators
on \(X\) of the retained colors at \(u\). This map into \(L^2(X)^r\)
is weakly Borel by Fubini and separability. We have
\begin{equation}\label{eq:mass}
             \underset{u\to0}{\operatorname{ess\,lim}}
                       \sum_c\int_X f_{u,c}(x)\dd x=1 .
\end{equation}
Indeed, for each \(x\) all discarded colors have zero measure in
some common neighbourhood of zero, by finiteness. Along a decreasing
basis, the measure of \(x\) for which the neighbourhood works tends
to one. Fubini gives \eqref{eq:mass}.

Use the weak topology on
\[
 P=\{(p_c)_{c\le r}\in L^2(X)^r:p_c\ge0,\ \textstyle\sum_c p_c\le1
                                    \text{ a.e.}\}.
\]
This weakly closed subset of the unit ball is compact metrizable.
Define \(C(u)\) by
\[
       (u,p)\in\supp\Law(u,f_u)\quad\Longleftrightarrow\quad p\in C(u)
\]
for Haar \(u\). The support projects onto \(U\) by compactness and
full measure. By \eqref{eq:mass} and weak continuity of the total
mass, every \(p\in C(0)\) satisfies \(\sum p_c=1\) almost everywhere.

For \(p,q,\ell\in P\), write \(M=\widehat X\) and put
\begin{align*}
 B(p,q,\ell)
 &=\sum_c\int_{X^2}p_c(x)q_c(y)\ell_c(S^{-1}(x+y))\dd x\dd y\\
 &=\sum_{c=1}^r\sum_{\xi\in M}\widehat p_c(\xi)\widehat q_c(\xi)
                                   \widehat\ell_c(-t\xi).
\end{align*}
The identity follows
by convolution and Parseval. Each array has squared norm at most one.
On any set of summands where one specified factor is bounded by
\(\eta\), the absolute sum is at most \(\eta\) by Cauchy--Schwarz.
For \(p\in C(0)\) we have \(B(p,p,p)>0\). Indeed, color each point
by the first \(c\) with \(p_c(x)>0\), up to a null set, and apply
Theorem~\ref{thm:closed}. The product is positive on the resulting
monochromatic triples.

For each such \(p\) choose \(0<5\eta_p<B(p,p,p)\) and set
\[
 F_p=\{\xi\in M:\max_c|\widehat p_c(\xi)|\ge\eta_p/2\}.
\]
This set is finite. The tail at \((p,p,p)\) is bounded by \(\eta_p/2\).
Choose a closed neighbourhood \(A_p\) of \(p\) such that the real
part of the sum on \(F_p\) exceeds \(3\eta_p\) throughout \(A_p^3\).
This is possible by weak continuity of finitely many coefficients.
Use the two sets
\[
 \begin{split}
 D_p(q)&=\{\xi\notin F_p:\max_c|\widehat q_c(\xi)|>\eta_p/2\},\\
 E_p(\ell)&=\{\xi\notin F_p:\max_c|\widehat\ell_c(-t\xi)|>\eta_p/2\}.
 \end{split}
\]
Both have size at most \(4\eta_p^{-2}\), and the strict gap at \(p\)
off \(F_p\) gives the closure condition in Lemma~\ref{lem:select}.
For three sections in \(A_p\) we get \(B>\eta_p\) provided that
at each omitted frequency either the second or the third factor is
at most \(\eta_p\) in modulus for all colors. Indeed, split the
tail accordingly and apply the absolute sum bound twice.

Take
\[
 \Sigma_p=\supp\big(\one_{\{f_u\in A_p\}}\dd u\big).
\]
If \(C(u)\) meets \(\inter A_p\), every neighbourhood of \(u\)
contains a positive measure of sections in \(A_p\), so \(u\in \Sigma_p\).
Apply Lemma~\ref{lem:select} with \(\Omega=M\).
Since \(a=Tc'-b\in\inter\Sigma_p\), we may use Lemma~\ref{lem:fill}
with \(E=\{u:f_u\in A_p\}\), and we restrict \(v,w\) below to the
neighbourhoods of \(b,c'\) that it provides.
By \eqref{eq:seltwo}, the coefficients of \(q\) on \(E_p(\ell)\) have
modulus at most \(\eta_p/2\). Hence a positive measure of \(v\) near
\(b\) have \(f_v\in A_p\) and all coefficients on \(E_p(\ell)\) of
modulus less than \(\eta_p\), as these are finitely many weakly open
conditions satisfied at \(q\).
On a subset of positive measure the finite set
\[
             \{\xi\notin F_p:\max_c|\widehat f_{v,c}(\xi)|>\eta_p\}
\]
is constant, say \(J_0\), by countability. It misses \(E_p(\ell)\).
Using \(\ell\in C(c')\cap\inter A_p\), take a positive measure of
\(w\) near \(c'\) with \(f_w\in A_p\) and all coefficients on
\(-tJ_0\) of modulus less than \(\eta_p\).

By Lemma~\ref{lem:fill}, a positive measure of these pairs \((v,w)\)
also satisfy \(f_u\in A_p\), where \(u=Tw-v\). At each frequency outside
\(F_p\) either the second or the third factor is at most \(\eta_p\), by
the choice of \(J_0\), so \(B(f_u,f_v,f_w)>\eta_p\).
Changing variables to \((u,v)\) preserves Haar measure. Integrating
in \((u,v)\) and using the retention rule at \((z,w)\) proves
\eqref{eq:fibre}.
\end{proof}

\section{Two topological tools}\label{sec:top}

We now work towards Lemma~\ref{lem:select}. With the notation
\((X,T)\) for a nontrivial compact system, put
\[
 V=\Hom_{\Q}(M,\R),\qquad \pi:V\longrightarrow X,\quad
 v\longmapsto v\bmod 1,\qquad L=(T-\id)^{-1}.
\]
Use the same formula for \(T\) on \(V\) as on \(X\), and use \(L\)
on either space. In the topology of pointwise convergence \(V\) is
a countable product of real lines, by choosing a rational basis of
\(M\). Both \(T\) and \(L\) are continuous. The map \(\pi\) has dense
image but need not be open, so an interior statement in \(V\)
alone would be insufficient.

Our argument first finds a large set of simultaneous choices of
centres, measured by the cohomological index of a free involution.
We then fix their relative positions. The next lemma allows us to
do this while retaining a nonzero relative cohomology group in
the remaining variable, the common translation.

\subsection{Restriction to one fibre}
All homology and cohomology below are singular with coefficients
in \(\F_2\). In particular a nonzero cohomology class is detected
by a finite cycle. We use the following consequence of the product
theorem for singular chains.

\begin{lemma}[Restriction to a fibre]\label{lem:fibre}
Let \(W'\subset W\) be open in \(B\times Y\). If
\(H^q(W,W')\ne0\), there exist \(b\in B\) and \(j\le q\)
such that
\[
                  H^j(W_b,W'_b)\ne0,
 \qquad W_b=\{y:(b,y)\in W\}.
\]
\end{lemma}

\begin{proof}
For an open \(U\subset B\times Y\) take the double complex
\(D_{i,j}(U)\) freely generated by pairs of singular simplices
\((\sigma,\tau)\) of dimensions \(i,j\) such that
\(\operatorname{im}\sigma\times\operatorname{im}\tau\subset U\).
The boundaries act in the two coordinates. Its total complex
computes \(H_*(U)\), naturally for inclusions. Indeed the natural
Eilenberg--Zilber chain equivalence and its homotopies
\cite[Theorem 9.7.1(1)]{Dieck} preserve
the subcomplexes coming from each rectangle \(B_0\times Y_0\subset U\),
by naturality under inclusions. Take the sum of these subcomplexes
over all such rectangles, allowing arbitrary subsets. On the tensor
side this gives exactly \(D(U)\). On the singular side it gives the
chains small for the cover by rectangles, whose interiors cover \(U\).
The small-chain theorem gives the assertion \cite[Proposition 2.21]{Hatcher}.
The long exact sequences give the relative version for \(D(W)/D(W')\).

Suppose all the indicated fibre groups vanish. The corresponding
relative homology groups vanish too. Take a relative total cycle
of degree \(q\), delete all terms in \(D(W')\) and consider the
part of largest remaining horizontal degree \(i\), if any. For a fixed horizontal simplex \(\sigma\) its coefficient
there is a vertical chain \(c_\sigma\) of degree \(q-i\). Its
boundary is zero modulo \(W'\) over the whole of
\(\operatorname{im}\sigma\). Thus at each \(b\) in that image it
has a filling
\[
                    c_\sigma=\partial d_b+e_b,\qquad
 d_b\in C_{q-i+1}(W_b),\quad e_b\in C_{q-i}(W'_b).
\]
Each filling works on an open neighbourhood of \(b\) by openness
and compactness of the finitely many simplex images. Subdivide
horizontally until every subsimplex admits one filling over its
whole image. One subdivision depth works for the finitely many
\(\sigma\)'s. Horizontal subdivision is chain homotopic to the
identity on the relative total complex since the standard homotopy
stays within the original simplex image.

Subtract the total boundaries of the resulting pairs of horizontal
subsimplices and vertical fillings. This removes the top horizontal
degree, leaving only smaller ones modulo \(W'\). Repeating down to
degree zero shows that the original cycle bounds. This contradicts
\(H^q(W,W')\ne0\).
\end{proof}

\subsection{Antipodal index}

For a free involution on \(Y\), write \(\bar Y\) for its orbit space and
\(w_Y\in H^1(\bar Y)\) for the class of the double cover. The spaces we use
are metrizable and the involutions give genuine two-sheeted coverings.
Set
\[
 h(Y)=\sup\{d\ge0:w_Y^d\ne0\},\qquad h(\varnothing)=-1.
\]
We recall three facts, with details for the product statement.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em,itemsep=3pt]
\item An equivariant map \(Y\to Z\) gives \(h(Y)\le h(Z)\) by naturality.
The antipodal sphere \(S^d\) has height \(d\) by the cohomology of
\(\R P^d\).
\item If invariant open sets \(Y_a\) cover \(Y\) and
\(w_{Y_a}^{e_a}=0\) with \(e_a>0\), then \(w_Y^{\sum e_a}=0\) for
a finite such cover. Indeed lift the powers to the cohomology of
the pairs \((\bar Y,\bar Y_a)\) and take their relative cup product.
\item With the diagonal involution,
\(h(Y_1\times Y_2)=\min(h(Y_1),h(Y_2))\).
\end{enumerate}

For (iii), compare \cite[Corollary 2.5]{DKV} for polyhedra. Suppose \(w_i^d\ne0\) on
\(B_i=\bar Y_i\), with \(w_i=w_{Y_i}\). Let
\[
 \rho:(Y_1\times Y_2)/\{\pm1\}\longrightarrow B_1\times B_2 .
\]
This double cover has class \(w_1+w_2\), suppressing pullbacks.
Its pullback on cohomology has kernel the image of cup product with
\(w_1+w_2\), by the double-cover exact sequence. To recall the latter,
there is a short exact sequence of cochain complexes consisting of
pullback from the base followed by summation over the two lifts of
each simplex back to the base. The connecting homomorphism is cup
product with the cover class. Indeed lift the constant \(1\) to a
zero-cochain choosing one sheet at each point. Its coboundary descends
to the cocycle recording changes of sheet along edges. Multiplying the
chosen lift by a pulled-back cocycle gives the general formula.

Take \(d\)-cycles \(z_i\) on \(B_i\) pairing to one with \(w_i^d\).
The class
\[
 Z=\sum_{j=0}^d
      (w_1^{d-j}\frown z_1)\times (w_2^j\frown z_2)
\]
satisfies \((w_1+w_2)\frown Z=0\) by cancellation of consecutive
terms, whereas \(\pair{w_1^d}{Z}=1\).
Indeed only \(j=d\) contributes to this last pairing.
Thus \(\rho^*w_1^d\ne0\). Pulling back \(Y_1\to B_1\)
along the first projection composed with \(\rho\) gives exactly
the diagonal double cover, so its class has nonzero \(d\)-th power. The opposite inequality follows by
projection. Iteration gives the assertion for every finite product.

We will also use the following consequence of the exact sequence.
If \(A\subset Y\) is invariant and
\(H^d(\bar Y,\bar Y\setminus\bar A)\ne0\), with \(\bar A\) the
image of \(A\) in the quotient, then
\begin{equation}\label{eq:lift}
                H^q(Y,Y\setminus A)\ne0
                \quad\text{for some }0\le q\le d .
\end{equation}
Indeed, the same short exact sequence works for relative cochains.
Vanishing upstairs in all these degrees would imply vanishing
downstairs successively in degrees \(0,\ldots,d\).

\section{Interior for sums in the real space}\label{sec:sums}

We give the version of the argument of \cite[Section 5]{Alweiss}
that we need. Lemma~\ref{lem:fibre} also gives a short way to
control the number of linear constraints that a local support can
satisfy.

\subsection{Local supports}

If \(A\) is relatively closed in an open subset \(B\) of \(V\), let
\[
 q_B(A)=\min\{j\ge0:H^j(U,U\setminus A)\ne0
                       \text{ for some open } U\subset B\},
\]
with value \(\infty\) if there is no such \(j\). We omit the
subscript when \(B=V\). We have \(q_B(A)=0\) precisely when \(A\)
has nonempty interior, as \(V\) is locally path connected.

If \(A'\subset A\) is relatively closed in \(B\), then for every
open \(U\subset B\) the map
\begin{equation}\label{eq:mono}
 H^j(U,U\setminus A')\longrightarrow H^j(U,U\setminus A)
                 \quad\text{is injective for }j\le q_B(A).
\end{equation}
In the exact sequence of the triple the preceding group is
\(H^{j-1}(U\setminus A',U\setminus A)=0\). In particular
\(q_B(A')\ge q_B(A)\).

Let \(q=q_B(A)<\infty\), and choose a nonzero
\(\alpha\in H^q(U,U\setminus A)\) with \(U\) open in \(B\).
Define its support \(Z\) to consist of the points of \(U\) at which
\(\alpha\) restricts nontrivially to every open neighbourhood in \(U\).
Then \(Z\subset A\) is relatively closed in \(U\).
The restriction of \(\alpha\) to \(U\setminus Z\) vanishes.
Indeed, if the restriction vanishes on two open sets it vanishes
on their union by relative Mayer--Vietoris, since the group in
degree \(q-1\) on their intersection is zero by minimality.
This passes to arbitrary unions by testing on finite relative cycles,
whose images are compact. In particular \(Z\ne\varnothing\).
The exact sequence of the triple now lifts \(\alpha\) to
\(H^q(U,U\setminus Z)\).

We call a nonempty relatively open subset \(P\) of such a \(Z\) a
\emph{patch of degree \(q\)}. In particular \(P=Z\cap U'\) with
\(U'\) open in \(U\), and \(H^q(U',U'\setminus P)\ne0\). This remains
true on every nonempty relatively open subpatch, using the corresponding
smaller \(U'\). Patches are locally closed, hence completely metrizable
in a compatible metric.

\subsection{The linear constraints}

Let \(V^*\) denote the continuous real dual of \(V\). For a patch \(P\)
write
\[
 \mathcal L(P)=\{\ell\in V^*:\ell\text{ is constant on each compact
                          connected subset of }P\}.
\]
The constant may depend on the connected subset.

\begin{lemma}\label{lem:constraints}
If \(P\) has degree \(q\), then \(\dim\mathcal L(P)\le q\).
There is a nonempty relatively open subpatch on which this space
is unchanged by any further nonempty relatively open restriction.
\end{lemma}

\begin{proof}
Otherwise take \(q+1\) independent functionals in \(\mathcal L(P)\).
Choose a \((q+1)\)-dimensional linear subspace \(Y\) on which the
tuple of functionals is an isomorphism onto \(\R^{q+1}\).
The complementary space is the common kernel, giving a topological
product decomposition of \(V\).
Apply Lemma~\ref{lem:fibre} to \((U',U'\setminus P)\) in these
coordinates, taking \(Y\) as the fibre. We get an open
\(D\subset\R^{q+1}\) and \(F\) relatively closed in \(D\)
with \(H_j(D,D\setminus F)\ne0\) for some \(j\le q\).
Every compact connected subset of \(F\) is a singleton.

Here is the elementary contradiction. Take a relative cycle
representing a nonzero class and restrict to a relatively compact open \(D_0\) containing its image
with \(\cl{D_0}\subset D\). Its class is still nonzero for
\((D_0,D_0\setminus K)\) where \(K=F\cap\cl{D_0}\).
The connected components of the compact metric space \(K\) are points, so
\(K\) has finite clopen partitions into sets of arbitrarily small
diameter.

For a finite clopen partition of \(K\), relative Mayer--Vietoris
splits \(H_j(D_0,D_0\setminus K)\) into the sum of the corresponding
groups for the pieces. For two pieces their complements in \(D_0\)
form an open cover, giving this splitting directly. Choose nested
pieces \(K_l\) of diameter tending to zero on which the cycle
remains nonzero. It remains nonzero relative to their intersection
\(\{v\}\) too, since any finite bounding chain modulo the complement
of \(v\) would give a bounding chain modulo the complement of \(K_l\)
for large \(l\). But \(H_j(D_0,D_0\setminus\{v\})=0\) for
\(j<q+1\), by excision if \(v\in D_0\), and trivially otherwise.

Finally \(\mathcal L(P)\) can only increase under restriction.
Maximise its dimension among subpatches to obtain the last assertion.
\end{proof}

\subsection{Many summands}

The next lemma is a version of the closure-of-sums statement in
\cite[Lemma 5]{Alweiss}. We include the argument since the distinction
between \(\pi V\) and \(X\) is important in the application.

\begin{lemma}\label{lem:sums}
Let \(Q\ge1\) and \(m>Q(Q+1)\). Let \(P_0,\ldots,P_{m-1}\)
be patches of degrees at most \(Q\), with \(\mathcal L(P_j)\)
unchanged on nonempty relatively open subpatches. Suppose that
\[
            \bigcap_{j\in I}\mathcal L(P_j)=\{0\}
\]
for every consecutive block \(I\) of \(Q+1\) indices.
Then \(\cl{P_0+\cdots+P_{m-1}}\) has nonempty interior in \(V\).
The conclusion holds after independent nonempty relatively open
restrictions of the patches.
\end{lemma}

\begin{proof}
Make any of the indicated restrictions at the outset. For
\(1\le k\le m\) let \(F_k=\cl{\sum_{j<k}P_j}\).
Each \(F_{k+1}\) contains a translate of \(F_k\), so the integers
\(q(F_k)\) are nonincreasing by \eqref{eq:mono}.
Moreover \(q(F_1)\le Q\) since on an open neighbourhood in which
\(P_0\) is relatively closed we have the indicated nonzero class.
If \(F_m\) has empty interior, these integers all lie in \([1,Q]\).
There is a run of at least \(Q+2\) equal values. Put
\[
 A=F_k,\qquad G=F_{k+Q+1},\qquad
 q(A)=q(G)=q'\ge1,\qquad I=\{k,\ldots,k+Q\}.
\]

\emph{Local translations.}
Take a degree \(q'\) class with support \(Z\subset A\) as above,
and \(a\in Z\). Restrict to a cylinder \(a+B_4\) in its domain,
where \(B_s=\{v:\|\varpi v\|_\infty<s\}\) and
\(\varpi:V\to\R^n\) is a finite coordinate projection with rescaled axes.
Choose nonempty relatively open \(Y_j\subset P_j\) of \(\varpi\)-diameter
less than \(1/2\) and \(y_j\in Y_j\), for \(j\in I\).
For fixed \(j\) put \(z=\sum_{i\in I\setminus\{j\}}y_i\).
We have \(A+z+v\subset G\) for \(v\in Y_j\).
Translate the class by \(z+v\), restrict it to the common domain
\(D=a+z+y_j+B_2\), and map it to \(H^{q'}(D,D\setminus G)\).

For \(v\) in any compact connected subset \(C\subset Y_j\)
the resulting class is constant. Indeed, against any one relative
cycle the pairing is locally constant. Translate the cycle back by
\(z+v\). Its image lies in \(a+B_4\) and its boundary avoids \(A\).
Both conditions persist in the straight-line homotopy arising from
a sufficiently small change of \(v\), by compactness. The prism
formula proves the assertion about the pairing. Connectedness and
duality over a field now give constancy of the class.

By \eqref{eq:mono} the maps enlarging supports to \(G\) are injective
on every smaller open set as well. Thus these equal classes have
equal supports, giving
\begin{equation}\label{eq:local}
   x\in Z\quad\Longleftrightarrow\quad x+v-v'\in Z
        \qquad(x\in a+B_1,\ v,v'\in C).
\end{equation}

\emph{From local translations to interior.}
Let \(\Lambda\) be the subgroup generated by all the differences
\(C-C\) just obtained, over all \(j\in I\). This subgroup is
connected, since the generating sets are connected and contain
zero. The closure of its image in any finite coordinate projection
is a connected closed subgroup of a Euclidean space, hence a real
linear subspace. If \(\Lambda\) were not dense, one such subspace
would be proper. A nonzero functional vanishing on it would give a
member of every \(\mathcal L(Y_j)=\mathcal L(P_j)\), a contradiction.

Let \(w\in\Lambda\cap B_{1/3}\) and \(\delta>0\). Write \(w\) as a sum of
allowed differences. Using finite chains in the sets \(C\), subdivide
these to get \(w=w_1+\cdots+w_N\), where each \(w_i\) is again a
difference of two points of one of the sets \(C\) and
\(\|\varpi w_i\|_\infty\le\delta\). The vectors
\(\varpi w_i-N^{-1}\varpi w\) sum to zero and have norm at most
\(2\delta\). By the Steinitz lemma (see \cite{Barany}) we can order the
\(w_i\) so that every partial sum of these vectors has norm at most
\(4n\delta\). Then every partial sum of the \(w_i\) has \(\varpi\)-norm
at most \(\|\varpi w\|_\infty+4n\delta\), which is less than one if
\(\delta\) is small enough. Starting from \(a\) and applying
\eqref{eq:local} at each step gives \(a+w\in Z\).
By density and relative closedness, \(a+B_{1/3}\subset Z\).
This contradicts \(q(A)\ge1\).
\end{proof}

\section{The passage to the compact group}\label{sec:compact}

We will apply Lemma~\ref{lem:sums} to shifted patches. We first
record the linear independence used in doing so. An element of \(V^*\)
is a finite real linear combination of evaluations on \(M\), so
\(V^*=M\otimes_{\Q}\R\). This embeds into a direct sum of copies of
\(\R(t)\) by choosing a \(\Q(t)\)-basis of \(M\). Indeed, in any
finite relation one may clear common rational polynomial denominators
and compare coefficients. The operator \(T^*\ell=\ell\circ T\) acts
as multiplication by \(t\). Thus the successive iterates of any
nonzero \(\ell\) are linearly independent over \(\R\).

\begin{lemma}\label{lem:thin}
Let \(P_s\), \(s\in\N\), be patches of degrees at most \(Q\ge1\)
on which the spaces \(\mathcal L(P_s)\) are stable under restriction.
There is an infinite subsequence such that, for all
\(s_0<\cdots<s_Q\) in it,
\[
                  \bigcap_{k=0}^Q(T^*)^{-k}\mathcal L(P_{s_k})=0.
\]
\end{lemma}

\begin{proof}
As in \cite[Section 6.4]{Alweiss}, color increasing lists of each
length \(l=1,\ldots,Q+1\) by the dimension of
\[
 F(s_0,\ldots,s_{l-1})
       =\bigcap_{k=0}^{l-1}(T^*)^{-k}\mathcal L(P_{s_k}).
\]
By Lemma~\ref{lem:constraints} all dimensions are at most \(Q\).
Use infinite Ramsey successively, obtaining dimensions \(d_l\)
depending only on length. They are nonincreasing. If \(d_{Q+1}>0\)
then \(d_l=d_{l+1}>0\) for some \(l\). By inclusion and dimension,
\[
 F(s_0,\ldots,s_{l-1})=F(s_0,\ldots,s_l)
                     =(T^*)^{-1}F(s_1,\ldots,s_l).
\]
Appending the same \(l\) later indices to any two lists of length
\(l\) and iterating gives equality of their spaces. The common
space is nonzero, finite dimensional and \(T^*\)-invariant, which
contradicts the independence just proved.
\end{proof}

For a finite-dimensional rational subspace \(H\subset M\) put
\[
 X_H=\{t'\in X:t'|_H=0\}.
\]
The elements of \(V\) vanishing on \(H\), reduced modulo one, are
dense in \(X_H\). This follows by applying duality to \(M/H\), since
\(\Q\)-linear maps \(M/H\to\R\) separate every nonzero vector from
zero modulo one. In particular \(\pi V\) is dense in \(X\).

\Needspace{12\baselineskip}
\begin{lemma}[Interior points for a common family]\label{lem:sequence}
Suppose \(D\subset X\) is closed, \(W\subset V\) is open, and
\[
                 H^q(W,W\setminus\pi^{-1}D)\ne0 .
\]
Let \(O\subset X\) be dense open and fix any
\(\beta_1,\ldots,\beta_n\in V\). There exist \(m\ge1\),
\(v_*\in W\) and a sequence \(a_s\in D\) tending to
\(a_*=\pi v_*\) such that
\begin{equation}\label{eq:target}
       \pi(\beta_i+Lv_*)+\sum_{k=0}^{m-1}T^k(a_*-a_{s_k})\in O
                       \quad(1\le i\le n)
\end{equation}
for every increasing \(m\)-tuple \(s_0<\cdots<s_{m-1}\), where \(L=(T-\id)^{-1}\).
\end{lemma}

\begin{proof}
\emph{One fixed set of character constraints.}
Choose a relative \(q\)-cycle \(\sigma\) representing a nonzero
homology class. We may shrink \(W\) to a finite union of basic open
cylinders containing the compact image \(K\) of \(\sigma\), since
a bounding chain there would also be a bounding chain in the original
pair. Choose a finite-dimensional rational subspace \(H\subset M\)
containing all coordinates defining these cylinders. Enlarge \(H\)
so that every point of \(X\) agreeing on \(H\) with the reduction of
any point of the boundary chain of \(\sigma\) avoids \(D\).
This is possible by a finite cover of the compact reduced boundary
image by open cylinders disjoint from \(D\).
For every \(t'\in X_H\) the same cycle represents a nonzero class in
\begin{equation}\label{eq:offset}
 H_q(W,W\setminus A_{t'}),\qquad
 A_{t'}=\{v\in W:t'+\pi v\in D\}.
\end{equation}
Indeed, if \(t'=\pi w\) and \(w|_H=0\), translate a hypothetical
bounding chain by \(w\). The translated cycle is homologous to the
original one relative to \(W\setminus\pi^{-1}D\), by the straight-line
homotopy. The set \(W\) is unchanged by each intermediate
translation, and the prism on the boundary avoids \(\pi^{-1}D\)
because the values on \(H\) stay fixed. This is impossible. For arbitrary
\(t'\), if \(\sigma\) bounded modulo \(W\setminus A_{t'}\), the same
finite filling would work for all sufficiently close offsets, since
the remainder chain has compact image missing the closed set after
translation. Use density of the real offsets.

\emph{Choosing the compact offsets.}
Fix \(Q=\max(q,1)\) and take
\(m>\max(\dim_{\Q}H,Q(Q+1))\). The continuous homomorphism
\[
 X_H^m\longrightarrow X,\qquad
 (t_0,\ldots,t_{m-1})\longmapsto-\sum_{k<m}T^k t_k
\]
is open and onto. Indeed the annihilator of its image is
\(\bigcap_{k<m}t^{-k}H\), which is zero by independence of
\(\xi,t\xi,\ldots,t^{m-1}\xi\) for \(\xi\ne0\). Its image is compact,
and a continuous surjection of compact groups is open.

The set of \(u\in X\) for which
\[
                  \{v\in V:u+\pi v\in O\}
                  \text{ is dense open in }V
\]
contains a dense \(G_\delta\). It suffices to require membership in
\(O\) after adding the images of each member of a fixed countable
dense subset of \(V\). By openness of the displayed homomorphism
and Baire's theorem we may choose \(t_s\in X_H\), \(t_s\to0\),
so that this property holds for \(u=-\sum_{k<m}T^k t_{s_k}\) on
\emph{every} increasing \(m\)-tuple. Explicitly take a product of
open neighbourhoods of zero in \(X_H\) shrinking to zero.
Each tuple map is still open into \(X\)
on this product, so each tuple imposes a residual condition.
The countable product is completely metrizable in a compatible metric.

\emph{Choosing the real patches.}
Fix a compatible metric on \(V\) and put
\(W_s=\{v\in W:\dist(v,K)<1/s\}\), numbering from \(s=1\).
By \eqref{eq:offset} the class of the same cycle is still nonzero
in the pair restricted to \(W_s\), so \(q_{W_s}(A_{t_s}\cap W_s)\le q\).
Take a patch \(P_s\) of this minimal degree inside \(A_{t_s}\cap W_s\),
using Lemma~\ref{lem:constraints} to make its linear constraint
space stable. Choose \(v_s^0\in P_s\). Passing to a subsequence
gives \(v_s^0\to v_*\in K\), by compactness of \(K\). Restrict
each patch to distance less than \(1/s\) from \(v_s^0\).
Thus \emph{every} subsequent choice \(v_s\in P_s\) tends to this
same \(v_*\). Thin once more by Lemma~\ref{lem:thin}. Keep the
original indices during these restrictions.

We will take \(a_s=t_s+\pi v_s\). For a fixed tuple and fixed \(i\),
condition \eqref{eq:target} is now
\begin{equation}\label{eq:openc}
 -\sum_{k<m}T^kt_{s_k}
 +\pi\left(\beta_i+Lv_*+\sum_{k<m}T^k v_*-
                              \sum_{k<m}T^k v_{s_k}\right)\in O .
\end{equation}
This is an open condition on \(\prod_s P_s\), and it is dense.
To check density, impose arbitrary nonempty relatively open
restrictions on the relevant patches. The possible values of the
last sum in parentheses have closure with nonempty interior in \(V\),
by Lemma~\ref{lem:sums} applied to \(T^kP_{s_k}\).
Indeed their constraint spaces are
\((T^*)^{-k}\mathcal L(P_{s_k})\), and the required vanishing for
each consecutive block follows from Lemma~\ref{lem:thin} after
removing its common power. On the other hand the allowed values of
this sum in \eqref{eq:openc} form a dense open set in \(V\) by our
choice of compact offsets. These two facts ensure an actual
intersection.

Baire's theorem on the product of the patches gives all conditions
simultaneously. Then \(a_s\in D\) and \(a_s\to a_*=\pi v_*\) as
required. Relabel the subsequence in increasing order.
\end{proof}

\section{Proof of the selection lemma}\label{sec:select}

We return to the notation of Lemma~\ref{lem:select}, using \(V,\pi,L\)
for the system \((U,T)\). We first arrange that all but a bounded
number of frequencies can be tested at once. Different centres will
have disjoint sets of exceptions.

\subsection{A bound for a union of open sets}
\begin{lemma}\label{lem:hitting}
Let \(Y\) be a metrizable space with a free involution \(v\mapsto-v\).
For each \(v\) let \(\mathcal D_v=\mathcal D_{-v}\) be a family of
subsets of a countable set, each of size at most \(K\), where \(K\ge1\).
For every \(J\) with \(|J|\le m\) suppose the set
\[
         O_J=\{v:J\text{ meets every member of }\mathcal D_v\}
\]
is open and has height less than \(e\), where \(e\ge1\).
Then \(h(\bigcup_{|J|\le m}O_J)<e\sum_{j=0}^m K^j\).
\end{lemma}

\begin{proof}
At a point of the union let \(j\) be the smallest size of a set
meeting every member. At most \(K^j\) sets of size \(j\) work.
Start with the empty set, choose a member still unhit by a fixed
rule and branch on its at most \(K\) elements. Each minimum set is
reached in \(j\) steps by following its elements.

For a fixed \(j\), enumerate all sets of that size as \(J_i\),
starting at \(i=1\). Choose continuous invariant functions
\(0\le g_i\le2^{-i}\) positive exactly on \(O_{J_i}\), using truncated
distance to the complement in an invariant metric. For each nonempty
finite set \(I\) of indices let
\[
       V_I=\{v:\min_{i\in I}g_i(v)>\sup_{i\notin I}g_i(v)\},
\]
taking an empty supremum as zero. These are open by uniform decay.
Each lies in \(O_{J_i}\) for \(i\in I\). For fixed \(j,|I|\) they
are disjoint, so their union has height less than \(e\), since its
quotient is a disjoint topological sum. At the original point, for
its minimum \(j\), take \(I\) to be all indices with positive value.
Then \(1\le |I|\le K^j\) and the point belongs to \(V_I\).
The finite open cover bound over the pairs \((j,|I|)\) proves the claim.
\end{proof}

\subsection{Choosing finitely many neighbourhoods}
Fix a decreasing symmetric open neighbourhood basis \(B_n\) at zero
in \(V\). Write \(C^\pm(v)=C(\pi v)\cup C(-\pi v)\). For open
\(G\subset P\) let
\[
      Y(G,n)=\{v\in B_n\setminus\{0\}: C^\pm(v)\subset G\}.
\]
These are open by compactness of the graph. Choose a minimal compact
\(J\subset C(0)\) such that \(h(Y(G,n))=\infty\) for every open
\(G\supset J\) and every \(n\). The full \(C(0)\) works since every
punctured neighbourhood contains antipodal spheres of arbitrarily
large dimension. For a descending chain of such compact sets, each
open neighbourhood of the intersection contains a member of the
chain by compactness. This gives a minimal \(J\), necessarily nonempty.

Choose a finite \(\Pcal\subset J\) such that the interiors of
\(A_p\), \(p\in\Pcal\), cover \(J\). For each such \(p\) fix a closed
neighbourhood \(A'_p\) of \(p\) inside \(\inter A_p\). Let \(K\ge1\)
bound all the sizes of \(D_p(q),E_p(q)\) for these \(p\).
Take a decreasing open neighbourhood basis \(G_n\) of \(J\) in
\(P\), with \(G_1\subset\bigcup_{p\in\Pcal}\inter A_p\), and put
\(Y_n=Y(G_n,n)\).

For any neighbourhood \(W\) of any \(p\in J\), the locus in \(Y_n\)
where \(C^\pm(v)\) misses \(W\) has bounded height for all large
\(n\). Indeed \(J\setminus\inter W\) is a proper compact subset of \(J\).
By minimality some open \(G\supset J\setminus\inter W\)
and some \(l\) satisfy \(h(Y(G,l))<\infty\). Eventually
\(G_n\subset G\cup\inter W\), so for \(n\ge l\) sufficiently large the
locus lies in \(Y(G,l)\).

\subsection{Avoiding an unknown finite set}
Say that \(L_n\) escapes finite sets if it is eventually disjoint
from each fixed finite set.

\begin{lemma}\label{lem:avoid}
After passage to a subsequence there are invariant open \(U_n\subset
Y_n\) with \(h(U_n)\to\infty\) and sets \(L_n\subset\Omega\) of
bounded size escaping finite sets with the following property.
Outside an invariant open subset of \(U_n\) of uniformly bounded
height, for every sign \(\epsilon\), every \(p\in\Pcal\) and every
\(J_0\subset\Omega\setminus L_n\) of size at most \(K\), there is
\begin{equation}\label{eq:test}
      q\in C(\epsilon\pi v)\cap A'_p,\qquad D_p(q)\cap J_0=\varnothing.
\end{equation}
\end{lemma}

\begin{proof}
Start with \(U_n=Y_n\), \(L_n=\varnothing\), and fixed sets
\(R_p=\varnothing\). At any stage call \(q\) admissible at \(v\)
for \(p\) if
\[
      q\in C^\pm(v)\cap A'_p,\qquad D_p(q)\cap R_p=\varnothing .
\]
For \(J_0\subset\Omega\setminus L_n\) of size at most \(2K\)
let \(O_n(p,J_0)\) consist of the \(v\in U_n\) where every
admissible \(q\) has \(D_p(q)\) meeting \(J_0\), including the case
of no admissible \(q\). This set is invariant and open. Its complement
is the projection along compact \(P\) of a relatively closed set,
since missing \(R_p\cup J_0\) imposes closed conditions.

\emph{Individual tests.}
If the heights of these open sets are not uniformly bounded on a
tail, pass to a subsequence with fixed \(p\) and tests \(J_{0,n}\)
for which \(h(O_n(p,J_{0,n}))\to\infty\). Replace \(U_n\) by these
open sets. Pass further so that
\[
             J_{0,n}=R\sqcup R_n
\]
with \(R\) fixed and \(R_n\) escaping finite sets. Indeed, take pointwise
convergence of the indicators and discard an initial segment so that
all elements of the finite limit set are present.
Adjoin \(R\) to \(R_p\) and \(R_n\) to \(L_n\).

On the new \(U_n\), every subsequently admissible \(q\) for this
\(p\) must have \(D_p(q)\) meeting \(R_n\), as it had to meet
\(J_{0,n}\) and must now miss \(R\). This persists under further
restrictions. The successive moving sets at each index are disjoint
because every new test avoids the current \(L_n\). After \(K+1\)
steps for this \(p\) no admissible \(q\) could remain. But the conditions
\(q\in A'_p\), \(D_p(q)\cap R_p=\varnothing\) contain a neighbourhood
of \(p\) by the closure hypothesis and finiteness of \(R_p\).
The consequence of minimality just proved would bound \(h(U_n)\).
Thus there are at most \(K|\Pcal|\) steps. The final \(L_n\) have
size at most \(2K^2|\Pcal|\) and still escape finite sets.

\emph{All tests and both signs.}
Fix \(p\). Apply Lemma~\ref{lem:hitting} on \(U_n\) to the family
of sets \(D_p(q)\setminus L_n\) over admissible \(q\), on the ground
set \(\Omega\setminus L_n\). We obtain a uniform height bound for
the union of the \(O_n(p,J_0)\) over tests of size at most \(2K\).
Let \(O_+,O_-\) be the open sets where some test of size at most
\(K\) fails for the indicated sign alone, still imposing \(R_p\).
They are exchanged by negation. Their intersection lies in the
preceding union by combining two failing tests. On the invariant
open set where the truncated distances to their complements in an invariant
metric differ,
the sign of the difference gives an equivariant map to \(S^0\).
Here we truncate at one and use one for an empty complement.
This covers the rest of \(O_+\cup O_-\). The open cover bound and
a finite union over \(p\) prove the claim on dropping the extra
conditions \(R_p\).
\end{proof}

\subsection{The common translation}
\begin{proof}[Completion of the proof of Lemma~\ref{lem:select}]
Choose \(n>|\Pcal|(K+1)\) and let \(e_0\ge1\) strictly exceed
the uniform exceptional height bound in Lemma~\ref{lem:avoid}.
Put \(d_0=e_0\binom n2\).
Choose successively \(n\) members \(U^{(i)}\) of the sequence in
that lemma and invariant open \(V_i\subset U^{(i)}\) of height at
least \(d_0\), with pairwise disjoint corresponding sets \(L^{(i)}\)
and with
\begin{equation}\label{eq:sep}
 Tv_j-v_i\in U^{(i)}
       \qquad(v_i\in V_i,\ v_j\in V_j,\ i<j).
\end{equation}
Indeed first choose compact symmetric subsets of height at least
\(d_0\). Nonvanishing of the \(d_0\)-th power of the cover class
is witnessed by a finite cycle on the quotient, and the preimage
of its compact image under the double cover is compact. Each later
set can be taken sufficiently close to zero by compactness of the
earlier sets and symmetry and openness of their ambient \(U^{(i)}\).
The exception sets escape finite sets. Finally enlarge the compact
sets slightly to invariant open sets preserving \eqref{eq:sep}.

Let \(D_i\subset U\) consist of all \(a\) for which \eqref{eq:test}
holds with \(C(\epsilon a)\) in place of \(C(\epsilon\pi v)\),
for both signs, all \(p\in\Pcal\) and all tests off \(L^{(i)}\)
of size at most \(K\). It is closed by projection along compact
\(P\) for each test and intersection over the tests. In
\(Y=\prod_i V_i\) take the relatively closed invariant set \(A\)
defined by \(\pi(Tv_j-v_i)\in D_i\) for all \(i<j\).
Its complement is covered by the inverse images of the exceptional
open sets under the equivariant maps in \eqref{eq:sep}. By the
product and open cover bounds,
\[
                    h(Y\setminus A)<d_0\le h(Y).
\]
Thus \(w_Y^{d_0}\) lifts to a nonzero relative class on the quotient.
By \eqref{eq:lift}, \(H^j(Y,Y\setminus A)\ne0\) for some \(j\le d_0\).

Make the invertible linear change of variables
\[
 v_i=\beta_i+Lh,\qquad \beta_1=0,\qquad
                  Tv_j-v_i=T\beta_j-\beta_i+h .
\]
It is a homeomorphism in the variables \((\beta_2,\ldots,\beta_n,h)\).
By Lemma~\ref{lem:fibre} we can fix \(\beta\) so that for the open
fibre \(W\) of \(Y\) and the closed set
\[
    D=\{a\in U:\pi(T\beta_j-\beta_i)+a\in D_i\text{ for all }i<j\}
\]
we have \(H^l(W,W\setminus\pi^{-1}D)\ne0\) for some finite \(l\).

Apply Lemma~\ref{lem:sequence} with \(O\) the dense open complement
of the finitely many boundaries of \(\Sigma_p\), \(p\in\Pcal\). Write
\[
 b_i=\pi(\beta_i+Lv_*),\qquad
 u_I=\sum_{k=0}^{m-1}T^k(a_*-a_{s_k})
 \quad\text{for }I=(s_0,\ldots,s_{m-1}).
\]
Then \(b_i+u_I\in O\) for all \(i,I\). Also \(C(b_i)\subset G_1\)
since \(\beta_i+Lv_*\in V_i\). As \(u_I\to0\) uniformly when
\(\min I\to\infty\), closedness of the graph and compactness let us
discard an initial segment so that \(C(b_i+u_I)\subset G_1\)
for all \(i,I\).

Choose \(p\in\Pcal\) for each \(i,I\) such that \(C(b_i+u_I)\)
meets \(\inter A_p\). Then \(b_i+u_I\in \Sigma_p\), hence it belongs
to \(\inter \Sigma_p\) by the choice of \(O\). By infinite Ramsey applied
to the vector of choices, it is constant on the \(m\)-tuples of
some infinite set. At least \(K+2\) positions have the same \(p\).
Let \(j\) be the last of these.

Fix \(I=(s_0,\ldots,s_{m-1})\) in this infinite set and take
\(s_m\) in it so late that
\[
       a_i=b_i+u_I+T^m(a_*-a_{s_m})\in\inter \Sigma_p
\]
for all the chosen earlier positions \(i\). Set \(I'=(s_1,\ldots,s_m)\),
\(c'=b_j+u_{I'}\), and take \(\ell\in C(c')\cap\inter A_p\).
At most \(K\) earlier positions have \(L^{(i)}\) meeting \(E_p(\ell)\)
by disjointness. For any remaining one we have the telescoping identity
\[
         Tc'-a_i
       = Tb_j-b_i-a_*+a_{s_0}
       = \pi(T\beta_j-\beta_i)+a_{s_0}\in D_i .
\]
The first equality follows by cancelling the terms with indices
\(s_1,\ldots,s_m\). The second uses \((T-\id)L=\id\).
Test at \(b=Tc'-a_i\) with \(J_0=E_p(\ell)\) and the positive sign.
This gives the required \(q\) in \(A'_p\subset\inter A_p\).
Taking \(a=a_i\) proves \eqref{eq:selone}--\eqref{eq:seltwo}.
\end{proof}

\section{Prime fields and polynomial relations}\label{sec:fourier}

\subsection{A uniform positive lower bound}
Let \(K\) be a compact metrizable abelian group and \(S\) an
automorphism of \(K\). A fractional \(r\)-coloring consists of
measurable \(f_c:K\to[0,1]\) with \(\sum_{c=1}^r f_c=1\) almost
everywhere. Write
\[
 \mathcal D_{K,S}(f)
 =\sum_{c=1}^r \int_{K^2}f_c(x)f_c(y)f_c(S^{-1}(x+y))
                      \dd\mu(x)\dd\mu(y)
 =\sum_{c=1}^r\sum_{\xi\in\widehat K}
              \widehat f_c(\xi)^2\widehat f_c(-S^*\xi).
\]
Here \(S^*\xi=\xi\circ S\) and \(\mu\) is Haar probability.
The identity follows by convolution and the series converge absolutely
by Parseval. For an ordinary coloring this is the probability of a
monochromatic triple when \(x,y\) are independent Haar points and
\(z=S^{-1}(x+y)\).

Let \(d_r\) be the infimum of this quantity over all fractional
\(r\)-colorings of compact systems \((X,T)\), allowing \(M\) to vary.

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:uniform}
We have \(d_r>0\). The infimum is attained by an ordinary measurable
coloring on the dual of a countably infinite dimensional vector
space over \(\Q(t)\). In particular, in Theorem~\ref{thm:closed}
one color gives an integral at least \(d_r/r\).
\end{theorem}

\begin{proof}
\emph{Compactness.}
Take a minimising sequence of fractional colorings \(f_{c,n}\)
on \(X_n=\widehat{M_n}\). We may assume \(M_n\ne0\), by adjoining
a copy of \(\Q(t)\) and pulling back the coloring without changing
its count. List the distinct frequencies
\(\xi_{1,n},\xi_{2,n},\ldots\) with nonzero maximal Fourier
magnitude in decreasing order of \(\max_c|\widehat f_{c,n}|\),
breaking ties arbitrarily and padding with distinct zero-coefficient
frequencies if the list is finite. Since
\(\sum_c\|f_{c,n}\|_2^2\le1\), we have
\[
   \sup_{j>k,\,c}|\widehat f_{c,n}(\xi_{j,n})|\le k^{-1/2}.
\]
The sum of the absolute values of all terms of the count beyond
this cutoff is at most \(k^{-1/2}\), by Cauchy--Schwarz on the
two remaining factors, summed over frequencies and colors.

Let \(M_0\) be the free vector space over \(\Q(t)\) on symbols
\(e_1,e_2,\ldots\). Each element \(\eta=\sum_j R_j(t)e_j\)
has evaluations \(\eta_n=\sum_jR_j(t)\xi_{j,n}\in M_n\).
By countability take a diagonal subsequence on which, for every
\(\eta\), the assertion \(\eta_n=0\) is eventually constant
and the \(r\) transforms at \(\eta_n\) converge. Those \(\eta\)
eventually evaluating to zero form a \(\Q(t)\)-subspace. Take \(M\)
to be the quotient. The images of the \(e_j\) remain distinct,
so \(M\ne0\).

On \(X=\widehat M\) write \(\chi_\eta(x)=\ee(x(\eta))\). For a
trigonometric polynomial \(g=\sum_\eta b_\eta\chi_\eta\) define
\[
  g_n(x)=\sum_\eta b_\eta \ee(x(\eta_n)),\qquad
  \Lambda_c(g)=\lim_n\int_{X_n} f_{c,n} g_n\dd\mu_n .
\]
Representatives of elements of \(M\) are immaterial for large \(n\).
The rules of multiplication and conjugation hold eventually for
every fixed finite list of polynomials. Orthogonality gives
\(\lim_n\int_{X_n}|g_n|^2\dd\mu_n=\int_X|g|^2\dd\mu\).
Consequently \(\Lambda_c\) is bounded in the \(L^2\) norm, is
nonnegative on \(|g|^2\), and \(\sum_c\Lambda_c(g)=\int g\dd\mu\).
By density and the Riesz representation theorem we obtain
\(f_c\in L^2(X)\) with \(\Lambda_c(g)=\int f_c g\dd\mu\),
\(f_c\ge0\) and \(\sum_c f_c=1\) almost everywhere. For positivity
one can uniformly approximate square roots of continuous
nonnegative functions by trigonometric polynomials.

For \(\eta\in M\) outside the list of images of the \(e_j\), the
frequency \(\eta_n\) eventually misses every fixed initial segment
of the list. Its limiting coefficient is zero. Passing to the limit
in the count first at fixed cutoff and then letting it grow proves
\(\mathcal D_{X,T}(f)=d_r\).

\emph{Realising the minimum by a coloring.}
Enlarge \(M\) by a direct sum of countably many copies of \(\Q(t)\)
and pull back the \(f_c\) by restriction to \(M\).
Let \(e_*\) generate one new summand. At each point \(x\) use
\(x(e_*)\in[0,1)\) to choose a color from consecutive intervals
of lengths \(f_1(x),\ldots,f_r(x)\), assigning null exceptions
arbitrarily. For independent Haar \(x,y\) and \(z=T^{-1}(x+y)\)
the three choices use
\[
        x(e_*),\qquad y(e_*),\qquad
        z(e_*)=x(t^{-1}e_*)+y(t^{-1}e_*).
\]
These are independent uniform circle variables, also independent
of the old coordinates, since \(e_*,t^{-1}e_*\) are rationally
independent. Thus the ordinary coloring has count exactly \(d_r\).
Theorem~\ref{thm:closed} proves strict positivity.
\end{proof}

\begin{remark}[The circle shift]
The infimum \(d_r\) is also the infimum for ordinary measurable
colorings of \(\T^\Z\) with \((Sx)_j=x_{j+1}\). Indeed the inclusion
\(\Z[t,t^{-1}]\subset\Q(t)\) dualises to a surjection onto this shift,
giving one inequality by pullback. Conversely, approximate a minimiser
in measure by a coloring depending on finitely many characters
\(\eta_a\). This is possible using boxes in finitely many coordinates,
and a change on measure \(\epsilon\) changes the count by at most
\(3\epsilon\). Write the \(\eta_a\) in a finite direct sum of copies
of \(\Q(t)\). The map
\[
        (R_j)_j\longmapsto D(t)\sum_j t^{jN}R_j(t)
\]
takes all \(\eta_a,t^{-1}\eta_a\) into \(\Z[t]\) for a suitable
nonzero common denominator \(D\). For large \(N\) it is injective
on their rational span by disjointness of the blocks of powers.
It commutes with multiplication by \(t^{-1}\), so using the resulting
characters of the circle shift preserves the joint law of the
character values on a triple. Indeed orthogonality determines every
Fourier coefficient of this law from the integer relations among
\(\eta_a,t^{-1}\eta_a\). This proves the converse inequality.
\end{remark}

\subsection{Comparison of the minima}

Write \(d_r(p,\lambda)\) for the minimum number of monochromatic
ordered solutions with pairwise distinct nonzero entries, divided
by \(p^2\), over all ordinary \(r\)-colorings of \(\F_p\).
The next theorem gives Theorem~\ref{thm:finite} and identifies
the limiting minimum along any sequence escaping all fixed
polynomial relations.

For an integer \(L\ge2\), form the polynomial \(B_L(t)\) by
multiplying together all the nonzero determinants of square matrices
of orders at most \(L^2\) with entries
\[
             a+bt,\qquad a,b\in\Z,\qquad |a|,|b|\le 2L .
\]
It is enough to use each distinct polynomial once.

\begin{theorem}\label{thm:effective}
If \(p>(4L+1)^{2L^2}\) and \(\lambda\in\F_p^\times\) satisfies
\(B_L(\lambda)\ne0\), then, for every \(r\),
\[
          d_r-\frac3L-\frac6p
       \ \le\ d_r(p,\lambda)\ \le\ d_r+\frac3L .
\]
In particular \(d_r(p,\lambda_p)\to d_r\) if \(p\to\infty\) and
every fixed nonzero integer polynomial is eventually nonzero
at \(\lambda_p\) modulo \(p\).
\end{theorem}

For example, \(\lambda_p=\lfloor\log p\rfloor\) escapes every fixed
polynomial relation, since the value of a fixed nonzero integer
polynomial eventually has absolute value strictly between \(0\) and \(p\).

\subsection{Transferring a smoothed coloring}

For related Fourier transfer arguments see
\cite[Section 3]{CS} for forms of bounded multiplier height and
\cite[Section 4]{Alweiss} for growing coefficients. Here we will
match only short relations which are linear in the operator.

Consider two compact abelian groups with automorphisms
\((K,S),(K',S')\) as above. Write
\(U=S^*\), \(U'=(S')^*\).
Given a fractional coloring \(f\) of \(K\), list the distinct
nonzero frequencies \(\xi_1,\ldots,\xi_d\) with
\(\max_c|\widehat f_c(\xi_j)|>1/L\). Thus \(d\le L^2\) by Parseval.
Use \(n\cdot\xi=\sum_j n_j\xi_j\) for \(n\in\Z^d\).

\begin{lemma}\label{lem:transfer}
Suppose there are frequencies \(\xi'_1,\ldots,\xi'_d\) on \(K'\)
such that, for \(\|a\|_\infty,\|b\|_\infty\le 2L\), \(a,b\in\Z^d\),
\begin{equation}\label{eq:match}
      a\cdot\xi+U(b\cdot\xi)=0
      \quad\Longleftrightarrow\quad
      a\cdot\xi'+U'(b\cdot\xi')=0 .
\end{equation}
Then there is a fractional coloring \(g\) of \(K'\) with
\[
              |\mathcal D_{K',S'}(g)-\mathcal D_{K,S}(f)|
                     \le 3/L.
\]
\end{lemma}

\begin{proof}
Use the nonnegative Fej\'er kernel \(F_L\) with Fourier coefficients
\((1-|k|/L)_+\), where \(u_+=\max(u,0)\). Put
\[
 w(n)=\prod_{j=1}^d(1-|n_j|/L)_+,\qquad
 C=\int_K\prod_{j=1}^d F_L(\xi_j(x))\dd\mu(x)
   =\sum_{n\cdot\xi=0}w(n)\ge1.
\]
Empty products are one. Write \(h_c\) for \(f_c\) convolved with
the product kernel divided by \(C\). The multiplier at \(\eta\) is
\[
             M(\eta)=C^{-1}\sum_{n\cdot\xi=\eta}w(n)\in[0,1].
\]
The upper bound also follows from nonnegativity and integral one
of the normalised kernel. At each listed \(\xi_j\) we have
\(M(\xi_j)\ge1-1/L\). Indeed sum over \(n\cdot\xi=0\) the inequality
\[
 \tfrac12\big(w(n+e_j)+w(n-e_j)\big)\ \ge\ (1-1/L)w(n)
\]
and use symmetry. Here \(e_j\) is the \(j\)-th coordinate vector.

It follows that \(\|\widehat h_c-\widehat f_c\|_\infty\le1/L\),
including at unlisted frequencies, since \(M(0)=1\).
Telescoping the three factors in the Fourier expression and applying
Cauchy--Schwarz to the other two in each term gives
\[
        |\mathcal D_{K,S}(h)-\mathcal D_{K,S}(f)|
             \le (3/L)\sum_c\|f_c\|_2^2\le3/L .
\]

Now put
\[
 g_c(y)=\frac1C\int_K f_c(x)
     \prod_{j=1}^d F_L\big(\xi'_j(y)-\xi_j(x)\big)\dd\mu(x).
\]
These functions are nonnegative. On expanding the kernels the sum
over \(c\) is one, since \(n\cdot\xi=0\) implies \(n\cdot\xi'=0\)
on the support of \(w\). The expansions for \(g_c\) and \(h_c\)
have identical coefficients \(w(n)\widehat f_c(n\cdot\xi)/C\)
indexed by \(n\), at respective frequencies \(n\cdot\xi'\)
and \(n\cdot\xi\). Two indices with nonzero weights give the same
frequency in one group exactly when they do in the other, by
\eqref{eq:match} applied to their difference. Also the relation
\(n'\cdot\xi=-U(n\cdot\xi)\) is preserved and reflected. Thus
\(\mathcal D_{K',S'}(g)=\mathcal D_{K,S}(h)\) exactly.
\end{proof}

\subsection{Matching the relations}

\begin{proof}[Proof of Theorem~\ref{thm:effective}]
Take the two systems to be the prime field with \(Sx=\lambda x\)
and a compact system of Section~\ref{sec:models}. Identify the prime-field
characters with \(\F_p\) by \(x\mapsto\xi x/p\bmod1\).
The relations in \eqref{eq:match} are given by rows
\[
       a+tb,\qquad \|a\|_\infty,\|b\|_\infty\le2L.
\]
In the finite system specialise \(t=\lambda\).
Since \(d\le L^2\) and \(B_L(\lambda)\ne0\), every collection
of these rows has exactly the same rank over \(\Q(t)\) and
after specialisation over \(\F_p\), by the minor criterion.

Given \(d\) frequencies in either system, take the rows giving zero
there. Every other row is outside their span, and remains so over
the other field. To transfer from \(\F_p\), take the quotient of
\(\Q(t)^d\) by the span of the zero rows, using the images of the
coordinate vectors as new frequencies. This embeds in a nonzero
countable \(\Q(t)\)-vector space, and gives \eqref{eq:match}.
To transfer to \(\F_p\), take a vector in the common kernel of
the specialised zero rows avoiding the kernel of every other row.
Each forbidden intersection has proportion \(1/p\) in that common
kernel. There are at most \((4L+1)^{2d}<p\) rows, so such a vector
exists. Its entries are the required frequencies.

Apply Lemma~\ref{lem:transfer} first to a minimising ordinary
prime-field coloring. Its count including all solutions is at most
\(d_r(p,\lambda)+6/p\), since each zero coordinate or equality
of two coordinates accounts for at most \(p\) triples. Transfer
to the compact system gives the lower bound. Conversely, transfer
a minimiser from Theorem~\ref{thm:uniform} to a fractional coloring
of \(\F_p\), and sample the color of each point independently with
these probabilities. On triples with distinct coordinates the
expected contribution is exactly the fractional one. Omitting
all other triples only decreases the fractional count, which gives
the upper bound.
\end{proof}

In particular \(d_r\) is computable in principle. Given \(L\), one
can find by search a prime above the stated threshold and a nonzero
\(\lambda\) with \(B_L(\lambda)\ne0\), since \(B_L\) is a fixed nonzero
integer polynomial. Enumerating all colorings determines
\(d_r(p,\lambda)\), hence an interval of length \(6/L+6/p\) containing
\(d_r\). Increasing \(L\) until the lower endpoint is positive
terminates, although this gives no practical bound.

\subsection{Proof of the prime-field criterion}
\begin{proof}[Proof of Theorem~\ref{thm:finite}(i)]
Since \(d_r>0\), take \(L>12/d_r\) and remove all factors
\(t,t-1,t-2\) from \(B_L\), obtaining an admissible polynomial.
Take \(C_r\) at least its height and at least the prime-size threshold
in Theorem~\ref{thm:effective}. Since \(H_p(\lambda)\le p\), we may
also ensure that \(6/p<d_r/4\). Suppose \(H_p(\lambda)>C_r\) and
\(\lambda\notin\{1,2\}\). The admissible polynomial does not vanish at
\(\lambda\), and neither do the removed factors, so \(B_L(\lambda)\ne0\).
Theorem~\ref{thm:effective} gives \(d_r(p,\lambda)\ge d_r/2\).

The cases \(\lambda=1,2\) remain. For them we may reduce \(c_r\)
and increase \(C_r\) by amounts depending only on \(r\). For
\(\lambda=1\), take \(m\) independent uniform points \(a_i\) of
\(\F_p\), where \(m\) is the \(r\)-color triangle Ramsey number.
Give edge \(ij\), \(i<j\), the color of \(a_j-a_i\). A monochromatic
triangle gives a Schur triple. For each fixed triangle the two
successive differences are independent uniform, so the monochromatic
probability is at least \(1/\binom m3\). For \(\lambda=2\), take \(m\)
large enough for van der Waerden's theorem for three-term progressions
and \(r\) colors. color \(j\in[m]\) by the color of \(a+jb\)
for independent uniform \(a,b\in\F_p\). When \(p>m\), the images
of the endpoints of each fixed progression are independent uniform
and its middle point is their average. The union bound again gives
monochromatic probability at least \(1/\binom m3\).
In either case deleting zero or repeated coordinates costs at most
\(6/p\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}(ii)]
Take an admissible \(P=\sum_{j=0}^d a_jt^j\) of height at most
\(H\) with \(P(\lambda)=0\) in \(\F_p\). We may assume \(H\) is
a positive integer. If \(d=0\), then \(p\le H\) and singleton
colors suffice. Suppose \(d\ge1\). Embed the additive group
\(\F_p\) in \(\T\) by \(x\mapsto x/p\), and use \([\,\cdot\,]_0\)
for the representative in \([-1/2,1/2)\). Put
\[
 W_j(x)=\lambda^j x/p\pmod1,\qquad
 V_j(x)=[W_{j+1}(x)-2W_j(x)]_0\quad(0\le j\le d).
\]
Set \(V(x)=(V_0(x),\ldots,V_d(x))\). Since \(\lambda\ne2\), the first coordinate ensures
\(V(x)\ne0\) for \(x\ne0\).

color zero separately. First record for each of \(W_0,\ldots,W_{d+1}\)
the arc of a partition into \(\lceil1/\epsilon\rceil\) equal arcs, where
\(\epsilon=(20(1+\sum|a_j|))^{-1}\). For a same-color nonzero
solution put \(X=V(x),Y=V(y),Z=V(z)\). Since
\(W_{j+1}(z)=W_j(x)+W_j(y)\), we have \(|Z_j|\le2\epsilon\)
and hence \(|X_j|,|Y_j|\le5\epsilon\) by the common arc colors.
The following relations, valid modulo one, therefore hold exactly in
\(\R\), since their integer errors have modulus less than one.
\begin{equation}\label{eq:realvectors}
 \sum_{j=0}^d a_jV_j=0\quad(V=X,Y,Z),\qquad
 X_j+Y_j=Z_{j+1}\quad(0\le j<d).
\end{equation}

Let \(m=100H\,4^H\), use the supremum norm, and record two more
pieces of information for each \(V\). Record the box of side \(1/m\)
containing \(V/\|V\|\) in a fixed grid on \([-1,1]^{d+1}\), and
record \(\lfloor m\log\|V\|\rfloor\bmod m^2\). Divide the three
vectors by the largest of their norms and call one of the resulting
unit vectors \(U\). Each normalised vector is within \(2/m\) of
either \(U\) or zero. Indeed if the integer parts agree then the
norms after normalisation are at least \(\exp(-1/m)\) and the
directions agree within \(1/m\). Otherwise the smaller norm is at
most \(\exp(-m+1/m)\).

Let \(s\in\{0,1,2\}\) count how many of the first two vectors are
near \(U\). If the third is near zero then \(s\ge1\) and
\eqref{eq:realvectors} gives \(|U_j|\le6/m\) for \(j<d\). Hence
\(|U_d|\le6dH/m\) by the polynomial relation, which is impossible.
If the third is near \(U\) we get
\[
 |U_{j+1}-sU_j|\le 6/m,\qquad
 |U_j-s^jU_0|\le 6\cdot2^j/m,\qquad
 |P(s)U_0|\le 6H\,2^{d+1}/m .
\]
Since \(|P(s)|\ge1\), we get
\(\|U\|\le (12H\,4^d+6\cdot2^d)/m<1\), again a contradiction.
The palette has size at most
\(1+\lceil1/\epsilon\rceil^{d+2}(2m+1)^{d+1}m^2=\exp(O(H^2))\),
as required.
\end{proof}

\section{The four-variable equation and its Fourier count}\label{sec:params}

We now prove Theorem~\ref{thm:four}. Recall
\[
                 h=k!,\qquad d=h^2+1,\qquad e=h-d .
\]
In particular \(d,e\) are coprime, \(e/d\to-1\), and
\(d\equiv1,\ e\equiv-1\) modulo every fixed integer eventually.
We need two rational numbers \(-b/q,-e/d\) such that the
denominators arising from polynomial expressions in the two ratios
have little common arithmetic structure. More precisely the conditions
on \(q,b\) will be
\begin{align}
 &q\equiv1\pmod d,\quad q>d,\quad
 \gcd(q,b)=\gcd(e,bq)=1,\quad
 3q<b<4q,\quad b/q\longrightarrow\pi,\label{eq:coeff}\\
 &\gcd\big(P(q,-b),Q(d,-e)\big)=O_{P,Q}(1)
       \quad\text{for fixed nonzero homogeneous }
              P,Q\in\Z[X,Y].\label{eq:gcd}
\end{align}
Here and henceforth in the arithmetic argument \(\pi\) is the usual
transcendental real number. The arguments apply to any subsequence
\(k\to\infty\) satisfying \eqref{eq:coeff}--\eqref{eq:gcd}.

\subsection{An explicit choice}
For a positive integer \(H\ge2\) define \(\beta_H\in[0,H)\cap\Z\)
by the Chinese remainder theorem. For every exact prime power
\(p^a\Vert H\) impose
\begin{equation}\label{eq:beta}
      \beta_H\equiv \kappa_p+
                 \sum_{\substack{s\ge1\\s!<a}}p^{s!}\pmod{p^a},
         \qquad \kappa_p=\lfloor\log_2 p\rfloor .
\end{equation}
Set
\[
        M_k=(d^k)!,\qquad q=(M_k+1)^3,
\]
and choose \(b\) nearest to \(\pi q\) subject to
\(b\equiv\beta_{M_k}\pmod {M_k}\), \(b\equiv1\pmod {M_k+1}\).
Then \(|b-\pi q|\le M_k(M_k+1)/2\). Since \(0<\kappa_p<p\)
and \(d,|e|\) both divide \(M_k\), all of \eqref{eq:coeff} follows.

\begin{lemma}\label{lem:separate}
These choices satisfy \eqref{eq:gcd}.
\end{lemma}

\begin{proof}
The ratios \(-e/d=1-h/d\) approach one through distinct values,
so \(Q(d,-e)\) is eventually nonzero and has absolute value at most
\(d^k\). Thus it divides \(M_k\).

More generally, whenever \(h\mid H\), \(q\equiv1\pmod H\) and
\(b\equiv\beta_H\pmod H\), the part of \(P(q,-b)\) supported on
primes dividing \(H\) is bounded in terms of \(P\) for large \(k\).
Indeed, put \(f(X)=P(1,-X)\). For each prime \(p\mid H\) we have
\(P(q,-b)\equiv f(\kappa_p)\pmod p\). For all sufficiently large
primes \(0<|f(\kappa_p)|<p\), since \(\kappa_p\to\infty\) and
\(f(\kappa_p)\) grows at most polynomially in \(\log p\).
For each remaining fixed prime put \(u_n=\kappa_p+\sum_{s=1}^n p^{s!}\).
Choose \(n\) so large that \(0<|f(u_n)|<p^{(n+1)!}\), possible since
\(u_n\to\infty\) and \(\log_p|f(u_n)|=O_{p,f}(n!)\).
Eventually \(v_p(H)\ge v_p(k!)\ge(n+1)!\). Then \(P(q,-b)\)
agrees with \(f(u_n)\) modulo \(p^{(n+1)!}\), fixing its valuation.
Take \(H=M_k\) to finish.
\end{proof}

\subsection{Several scales}
Fix \(r\) and suppose, for a sequence of \(k>r\) tending to infinity,
that \(\chi\) is an \(r\)-coloring of \(\N\) with no monochromatic
solution of \eqref{eq:four} having pairwise distinct entries.
Both the coloring and the parameters depend on \(k\). Put
\[
       N_i=q^{k-i},\qquad \chi_i(v)=\chi(q^iv)
                   \quad(v\in[N_i],\ 0\le i\le r).
\]
Each \(N_i\) grows faster than every fixed power of \(q\).
For \(i<j\) substitute \(q^iv_1,q^iv_2,q^iv_3,q^jv_4\)
in \eqref{eq:four} and divide by \(q^{i+1}\). This gives
\begin{equation}\label{eq:scaled}
 d(v_1+v_2)+ev_3+B_{ij}v_4=0,\qquad
                   B_{ij}=(bd-qe)q^{j-i-1}.
\end{equation}
Writing \(B=B_{ij}\), we have
\[
 \gcd(e,B)=1,\qquad B\equiv-e\pmod d,\qquad
            \frac{BN_j}{dN_i}=\frac bq-\frac ed\longrightarrow\pi+1 .
\]
In particular \(v_3\equiv v_4\pmod d\).
For a fixed color let \(Z\) count solutions in \([N_i]^3\times[N_j]\)
of that color under \(\chi_i,\chi_i,\chi_i,\chi_j\). Every solution
has a repeated original entry. For each of the six possible equalities,
one of the equated variables determines the other. After one further
choice the equation determines the last variable, whose coefficient is
nonzero. Thus
\begin{equation}\label{eq:negligible}
                 Z\le6N_i^2=o(N_i^2N_j/d).
\end{equation}

\subsection{Localisation on the circle}
We combine the last two variables before taking Fourier transforms.
Suppress the color \(c\), set \(a_i(v)=\one_{\{\chi_i(v)=c\}}\) and put
\[
 \begin{split}
 F_i(\xi)&=\frac1{N_i}\sum_{v\le N_i}a_i(v)\ee(-v\xi),\\
 H_{ij}(\xi)&=\frac d{N_iN_j}
 \sum_{\substack{v\le N_i,\,w\le N_j\\v\equiv w\pmod d}}
       a_i(v)a_j(w)\ee\big(-(ev+Bw)\xi/d\big).
 \end{split}
\]
All sums in positive integer variables start at one. The frequencies in
\(H_{ij}\) are integers. By orthogonality,
\begin{equation}\label{eq:integral}
    N_i\int_\T F_i(\xi)^2 H_{ij}(\xi)\dd\xi=\frac{dZ}{N_i^2N_j}=o(1).
\end{equation}
Both transforms are bounded and have derivative \(O(N_i)\).
Moreover
\[
   N_i\int_\T |F_i|^2\le1,\qquad
   N_i\int_\T |H_{ij}|^2=O(1).
\]
For the second bound, each value of \(ev+Bw\) occurs
\(O(1+N_j/|e|)=O(N_j/d)\) times, since \(w\) is fixed modulo
\(|e|\). Thus the absolute Fourier coefficients of \(H_{ij}\)
are \(O(1/N_i)\) and have bounded sum. Parseval gives the claim.

By Cauchy--Schwarz \(N_i\int |F_iH_{ij}|=O(1)\), so the contribution
in absolute value from \(|F_i|<\eta\) to \eqref{eq:integral} is
\(O(\eta)\). The rest is covered by \(O(\eta^{-3})\) intervals of
radius \(O(\eta/N_i)\). Indeed take a maximal disjoint collection
of arcs of radius \(c_0\eta/N_i\) centred where \(|F_i|\ge\eta\).
For \(c_0\) sufficiently small each contributes \(\gg\eta^3\) to
\(N_i\int |F_i|^2\) by the derivative bound. Doubling their radii
gives the cover.

\section{The Fourier limit with a common residue}\label{sec:lines}

The large values of \(F_i\) live on arcs of length comparable with
\(1/N_i\). We keep a real frequency line for each cluster of such
arcs, together with the additive relations between lines. The
congruence in \eqref{eq:scaled} requires us to keep some of these
relations across different scales.

\subsection{Frequency groups}
Fix a nonprincipal ultrafilter \(\U\) on the sequence of indices
in the contradiction argument. All limits and asymptotic statements
about sequences in this construction are along \(\U\). We use only
that each finite partition has a unique cell belonging to \(\U\),
that finite intersections of such cells belong to \(\U\), and that
sequences in compact Hausdorff spaces have unique limits along \(\U\).
For a scale \(N\to\infty\) let
\[
 \Tf_N=\T^{\N}/\{\theta:\|\theta\|_\T=o(1/N)\},\qquad
       \iota_N(u)=[u/N]\quad(u\in\R),
\]
with the sequence index understood. Here \(\|\cdot\|_\T\) denotes
distance to the nearest integer. The image of \(\iota_N\) is exactly
the set of classes of size \(O(1/N)\), by taking the limit of \(N\)
times a small real lift. Make this copy of \(\R\) an open subgroup
with its usual topology. Thus
\[
             \B_N=\iota_N(\R)\oplus\qtd
\]
is the open subgroup of classes within \(O(1/N)\) of a fixed rational
point, with discrete rational summand.

For \(0\le i\le r\) choose subgroups \(\Gamma_i\subset\Tf_{N_i}\)
containing \(\B_{N_i}\) and the sequences of interval centres from
Section~\ref{sec:params} for every color and every \(\eta=1/l\),
\(l\ge2\). At each \(l\) order the bounded number of centres and
pad the list with zeroes. We require two further properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=4pt]
\item A residue frequency is a class \([a/d]\) for an integer
sequence \(a\). Two such sequences agree exactly when their numerators
agree modulo \(d\) along \(\U\), since \(N_i/d\to\infty\).
Whenever a residue frequency occurs in one group, include it in all
the others. Denote the common subgroup of these frequencies by \(\Delta\).
\item For each \(i<j\) and \([\xi]\in\Gamma_i\), there is a division
\(d\theta=\xi\) on representatives in \(\T\) such that
\begin{equation}\label{eq:division}
              [e\theta]\in\Gamma_i,\qquad [B_{ij}\theta]\in\Gamma_j .
\end{equation}
\end{enumerate}

These requirements can be met with only countably many cosets of the
real line in each group. Start with the listed generators and iterate
both enlargements countably many times. Two residue frequencies on
a single line coincide by \(N_i/d\to\infty\). A division for each
additive generator modulo the line suffices, since choices can be
added. For \(u/N_i\) use \(u/(dN_i)\), giving the two real frequencies
\(-u,(\pi+1)u\) at the respective scales. For a fixed rational point
we may divide by taking that same point whenever \(d\equiv1\)
modulo its denominator. Finally
\(\Delta\cap\B_{N_i}=0\). Indeed \(a/d\) within \(O(1/N_i)\) of
a rational of fixed denominator \(l\) must equal it by spacing
\(1/(ld)\), and \(\gcd(l,d)=1\) eventually.

The pair in \eqref{eq:division} defines a continuous homomorphism
\begin{equation}\label{eq:pairmap}
 \Gamma_i\longrightarrow
      (\Gamma_i\oplus\Gamma_j)/\{(\delta,-\delta):\delta\in\Delta\}.
\end{equation}
Two allowed divisions of representatives of the same class differ
by \(a/d+o(1/(dN_i))\). After multiplying by \(e,B_{ij}\) the errors
vanish at the respective scales. The remaining differences belong to
the groups and are opposite residue frequencies since \(e+B_{ij}\equiv0
\pmod d\). This proves independence of the choice and additivity.
Continuity follows on the open real line.

\subsection{Dual groups}
We use ordinary Pontryagin duality, Plancherel and Fourier inversion
for locally compact abelian groups as in \cite{Folland}. Put
\[
 G_i=\widehat{\Gamma_i},\quad K_i=\B_{N_i}^{\perp}\subset G_i,\quad
 S=\R\times\hZ,\quad \hZ=\widehat{\Q/\Z},\quad D=\widehat\Delta .
\]
Write \(\rho:G_i\to S\), \(\sigma_i:G_i\to D\) for restriction.
Together they are onto by duality. Choose a splitting
\[
 \Gamma_i=\iota_{N_i}(\R)\oplus\Lambda_i,\qquad
 \Lambda_i=(\Q/\Z)\oplus\Lambda_i^0,\qquad \Delta\subset\Lambda_i^0 .
\]
Indeed the projection of \(\B_{N_i}\oplus\Delta\) onto
\(\B_{N_i}\) extends to a retraction on \(\Gamma_i\) because
\(\B_{N_i}\) is divisible. The retraction is continuous since it is the
identity on the open subgroup \(\B_{N_i}\). Its kernel is the required \(\Lambda_i^0\).
Thus \(\Lambda_i\) is countable discrete, \(G_i=S\times K_i\), and
\(\sigma_i\) depends only on \(K_i\). These groups are second countable.
Lebesgue measure on each frequency line is dual to the product of
Lebesgue measure and compact Haar probabilities on \(G_i\).

Dualising \eqref{eq:pairmap} gives a continuous homomorphism
\[
 R_{ij}:G_i\times_D G_j\longrightarrow G_i,\qquad
 G_i\times_D G_j=\{(v,w):\sigma_i v=\sigma_j w\}.
\]
Fix \(i<j\) and abbreviate \(R=R_{ij}\). On the real line the
multipliers are \(-1,\pi+1\). On a fixed rational frequency the
first multiplier is \(-1\), since \(e\equiv-1\) modulo every
fixed denominator eventually, and the second is the limiting residue
of \(B_{ij}\). Consequently in our splittings
\begin{equation}\label{eq:split}
 R((s,k),(t,l))=
   \big(-s+C_{ij}t,\ R^0_{ij}(k,l)+A_{ij}s+A'_{ij}t\big),
\end{equation}
where \(C_{ij}\) multiplies the real coordinate by \(\pi+1\) and
the profinite coordinate by the compatible limiting residues of
\(B_{ij}\). Here \(R^0_{ij}:K_i\times_D K_j\to K_i\) is the
restriction, and \(A_{ij},A'_{ij}:S\to K_i\) are continuous
homomorphisms obtained by setting \(k=l=0\). We use \(k,l\) as
compact group variables when no confusion with the sequence index
can arise.

\subsection{Conditional color measures}
The characters in \(\Delta\) need not record everything about the
coloring that is revealed by the residue modulo \(d\). To preserve
this additional dependence, we sample the color measures at all
scales together, using the same residue.

Put \(S_+=[0,1]\times\hZ\), \(G_i^+=S_+\times K_i\). For
\(\delta\in D\) let \(\mu_{i,\delta}\) be Haar probability on the
coset \(\sigma_i^{-1}(\delta)\) in \(K_i\), that is, a translate of
Haar probability on the kernel. The coset measures vary weakly
continuously by translation and the quotient topology. The Haar
probability \(\lambda_{ij}\) on \(K_i\times_D K_j\) is given by
\begin{equation}\label{eq:coset}
 \dd\lambda_{ij}(k,l)=\int_D
        \dd\mu_{i,\delta}(k)\dd\mu_{j,\delta}(l)\dd\delta .
\end{equation}
Indeed the right side is translation invariant. Both marginals are Haar.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:conditional}
There are Borel functions \(0\le f_{i,c}(s,k,a)\le1\) on
\(G_i^+\times[0,1]\) summing to one over colors almost everywhere.
Extend them by zero outside the strip. For a fixed color \(c\) put
\[
              f_i(s,k)=\int_0^1 f_{i,c}(s,k,a)\dd a.
\]
The pointwise ultralimits of \(F_i,H_{ij}\) at frequencies in
\(\Gamma_i\) are respectively the Fourier transforms of
\(f_i\dd g\) on \(G_i\) and the measure \(\nu_{ij}\) given by
\begin{equation}\label{eq:nu}
 \begin{split}
 \int\varphi\dd\nu_{ij}
    =\int &\varphi\big(R_{ij}((s,k),(t,l))\big)
             f_{i,c}(s,k,a)f_{j,c}(t,l,a)\\[-2pt]
          &\hspace{26mm}{}\cdot\dd s\dd t\dd\lambda_{ij}(k,l)\dd a .
 \end{split}
\end{equation}
Here \(a\) is uniform on \([0,1]\). The same functions work for all
pairs, and the two factors in \eqref{eq:nu} use the same \(a\).
\end{lemma}

\begin{proof}
Choose representatives \(\xi_\gamma\) for every \(\gamma\in\Lambda_i\),
using the same residue representatives at every scale for
\(\gamma\in\Delta\). At the finite stage choose \(b_0\bmod d\)
uniformly. For each scale record the points
\[
     \left(v/N_i,\ (v\xi_\gamma\bmod1)_{\gamma\in\Lambda_i}\right)
             \in[0,1]\times\T^{\Lambda_i},
           \qquad v\in[N_i],\quad v\equiv b_0\pmod d .
\]
For each color take the empirical measure of the points of that
color, normalised by the \emph{total} number in this residue at
that scale. Record also the common residue coordinates
\((b_0a'/d\bmod1)_{[a'/d]\in\Delta}\). The tuple of these coordinates
and all the measures has a limiting law along \(\U\), by compactness
of countable products of compact metric spaces and of the spaces of
subprobability measures on them.

The residue coordinates in the limit give a Haar point \(\delta\in D\).
The relations in \(\Delta\) hold along \(\U\), and the average of
each nontrivial residue character is zero there. Every additive
relation in \(\Lambda_i\) holds for its representatives up to
\(o(1/N_i)\), and so holds in the limit uniformly in \(v\le N_i\)
after evaluation. There are only countably many such relations.
Thus the limiting measures are supported on
\([0,1]\times\widehat{\Lambda_i}=G_i^+\) with \(\sigma_i k=\delta\).

We claim that almost surely the sum of the color measures at scale
\(i\) is \(\dd s|_{S_+}\dd\mu_{i,\delta}(k)\). Test at
\(\iota_{N_i}(u)+\gamma\) with \(\gamma\in\Lambda_i\).
If \(\gamma\notin\Delta\), then
\[
                  (N_i/d)\|d\xi_\gamma\|_\T\longrightarrow\infty .
\]
Otherwise \(\xi_\gamma\) would differ from a residue frequency by
\(O(1/N_i)\), hence \(\gamma\) would be a sum of a residue frequency
and a real-line element. The residue frequency would belong to
\(\Gamma_i\), hence to \(\Delta\), contradicting directness of the
splitting. Adding \(u/N_i\) preserves divergence. The geometric sum
bound on the progression now gives a uniform \(o(1)\) in \(b_0\).
If \(\gamma\in\Delta\), the average in the limit is
\(\ee(-\delta(\gamma))\int_0^1\ee(-ux)\dd x\) by a Riemann sum
estimate uniform in the residue. These are the transforms of the asserted measure.
Testing rational \(u\) and then using continuity suffices to make
the conclusion simultaneous almost surely.

Given \(\delta\), sample the whole tuple of limiting measures using
one uniform \(a\in[0,1]\), independent of \(\delta\). This is ordinary
disintegration on compact metric spaces followed by the inverse
distribution function after a Borel embedding in \([0,1]\).
Each component is dominated by the uncolored measure.
Take Radon--Nikodym derivatives jointly with respect to
\(\dd\delta\dd a\dd s|_{S_+}\dd\mu_{i,\delta}(k)\). Since
\(\delta=\sigma_i k\), these give precisely functions \(f_{i,c}(s,k,a)\).
Testing against a countable determining class shows that the conditional
densities agree almost surely with the sampled measures.

Averaging a single measure over the residue proves the first transform
identity. For the second, multiply the two conditional transforms
at the frequencies in \eqref{eq:division} and average. Indeed, at
the finite stage the two points are sampled independently in the same
residue. The numbers per residue are \(N_i/d+O(1)\) and \(N_j/d+O(1)\)
uniformly, so the resulting weights differ by a relative \(o(1)\)
from those defining \(H_{ij}\). For \(v\equiv w\pmod d\) we have
\[
       \ee(-(ev+Bw)\xi/d)=\ee(-ve\theta)\ee(-wB\theta).
\]
Evaluation of any fixed frequency in a \(\Gamma_i\) is represented
by continuous functions of the recorded coordinates, up to a uniform
\(o(1)\) error, using the first coordinate for the real-line part.
The derivative bounds also show that the transforms are well defined
on frequency classes. Passing to the limit and using
\eqref{eq:pairmap} gives \eqref{eq:nu}.
\end{proof}

\begin{lemma}\label{lem:inverse}
For every \(i<j\) and every color,
\[
                  \int_{G_i}(f_i*f_i)(-y)\dd\nu_{ij}(y)=0 .
\]
\end{lemma}

\begin{proof}
The convolution is continuous by \(L^2\) translation continuity.
Fourier inversion applies since \(\widehat f_i^{\,2}\) is integrable
by Plancherel. Thus the integral equals
\(\int_{\Gamma_i}\widehat f_i^{\,2}\widehat{\nu}_{ij}\).
On finitely many bounded intervals in distinct frequency lines of
\(\Gamma_i\), the integral of this product is the limit of the
corresponding pieces of \eqref{eq:integral}. Indeed a line with
representative \(\xi\) uses the change of variables
\(\xi+u/N_i\), absorbing the factor \(N_i\). Convergence on bounded
intervals is uniform along \(\U\) by the scaled derivative bounds
and a finite net. Distinct lines give disjoint arcs along \(\U\).

For fixed \(\eta=1/l\) the chosen centres for \(F_i\) lie on finitely
many lines. Sufficiently large bounded intervals on these lines
cover the selected arcs along \(\U\), since representatives on
the same line differ by \(O(1/N_i)\). The omitted finite-stage
integral is therefore \(O(\eta)\) in absolute value, also for any
larger finite collection of intervals containing these. Exhaust the
lines, using absolute integrability, and let \(\eta\to0\).
Equation~\eqref{eq:integral} gives the result.
\end{proof}

\section{Restriction to the compact groups}\label{sec:restrict}

We next remove the real and profinite coordinates. The crucial
feature of \eqref{eq:split} is the coefficient \(-1\) on \emph{both}
of these coordinates of the first input. It will allow two color
sections at the same scale to approach the origin together. We
keep the common parameter \(a\) in the last two factors.

For each \(i\), use uniform \(s\in S_+\) and take a point of
\[
       \supp\Law\big(s,(f_{i,c}(s,\cdot,\cdot))_{c\le r}\big)
\]
above \(s=0\), using the weak topology on bounded balls of
\(L^2(K_i\times[0,1])\). Such a point exists by compactness and
full support of the first marginal. Write the resulting functions
as \(h_{i,c}(k,a)\). They are nonnegative and sum to one almost
everywhere since these conditions are weakly closed. For fixed
\(c\) write \(h_i(k)=\int_0^1 h_{i,c}(k,a)\dd a\).
Taking preimages of a shrinking neighbourhood basis and removing
exceptional null sets gives sets \(E_{i,n}\subset S_+\) of positive
measure such that every choice \(s_n\in E_{i,n}\) satisfies
\begin{equation}\label{eq:weak}
     s_n\to0,\qquad f_{i,c}(s_n,\cdot,\cdot)\rightharpoonup h_{i,c},
        \qquad f_i(s_n,\cdot)\rightharpoonup h_i .
\end{equation}

\begin{prop}\label{prop:zero}
For each color and \(i<j\),
\begin{equation}\label{eq:compactzero}
 \int (h_i*h_i)(-R^0_{ij}(k,l))h_{i,c}(k,a)h_{j,c}(l,a)
                           \dd\lambda_{ij}(k,l)\dd a=0 .
\end{equation}
\end{prop}

\begin{proof}
We use twice the elementary implication
\[
  g_n\rightharpoonup g,\quad g'_n\rightharpoonup g'
       \quad\Longrightarrow\quad
  g_n\otimes g'_n\rightharpoonup g\otimes g'
\]
in \(L^2\) on a product of two probability spaces. Test first on
product functions and use density and boundedness. The two varying
factors must be on separate variables.

Abbreviate \(R^0_{ij},C_{ij},A_{ij},A'_{ij}\) by \(R^0,C,A,A'\).
Expand the convolution in Lemma~\ref{lem:inverse} at its second
input \((v,u)\) and use \eqref{eq:nu} and \eqref{eq:split}.
The integrand is nonnegative. Thus for almost every \(v,t\in S_+\),
\begin{equation}\label{eq:fourzero}
 \begin{split}
 0=\int &f_i(s-v-Ct,-u-R^0(k,l)-As-A't)\, f_i(v,u)\\
        &{}\cdot f_{i,c}(s,k,a)f_{j,c}(t,l,a)
             \dd s\dd u\dd\lambda_{ij}(k,l)\dd a .
 \end{split}
\end{equation}
Here \(s\in S_+\), \(u\in K_i\), and \(f_i\) is zero off its strip.

\emph{The second and fourth variables.}
Choose \((v_n,t_n)\in E_{i,n}\times E_{j,n}\) satisfying
\eqref{eq:fourzero}. In the first factor alone we can replace
\(v_n,t_n\) by zero at cost \(o(1)\). Indeed, drop the other
factors in the absolute error. For fixed \(k,l\) the map
\[
                 (s,u)\longmapsto(s,-u-R^0(k,l)-As)
\]
preserves product measure on the strip. Hence the error is at most
the \(L^1(G_i)\) translation difference of \(f_i\) at
\((v_n+Ct_n,A't_n)\), which tends to zero.

The varying factors are now \(f_i(v_n,u)\) and \(f_{j,c}(t_n,l,a)\).
The variables \(u\) and \((l,a)\) have product law. The other factors
give a fixed bounded test function of these variables after integrating
in \(s\) and in \(k\) conditionally on \(l\). The weak tensor limit
and nonnegativity give, for almost every \(s\in S_+\),
\begin{equation}\label{eq:twozero}
 \begin{split}
 0=\int &f_i(s,-u-R^0(k,l)-As)\,h_i(u)\\
        &{}\cdot f_{i,c}(s,k,a)h_{j,c}(l,a)
                   \dd u\dd\lambda_{ij}(k,l)\dd a .
 \end{split}
\end{equation}

\emph{The first and third variables.}
Choose \(s_n\in E_{i,n}\) satisfying \eqref{eq:twozero} and change
variables to \(x=-u-R^0(k,l)-As_n\). The factor \(h_i(u)\) becomes
\(h_i(-x-R^0(k,l)-As_n)\). Dropping \(-As_n\) here costs \(o(1)\)
by \(L^1(K_i)\) translation continuity, integrating in \(x\) first.
Now the two varying factors are \(f_i(s_n,x)\) and
\(f_{i,c}(s_n,k,a)\) on the separate variables \(x\) and \((k,a)\).
The fixed test function is \(h_i(-x-R^0(k,l))h_{j,c}(l,a)\)
averaged in \(l\) conditionally on \(k\). The weak tensor limit
gives \(h_i(x)\) and \(h_{i,c}(k,a)\). Integrating in \(x\)
gives \eqref{eq:compactzero}.
\end{proof}

\section{Realising both ratios and completing the proof}\label{sec:finish}

\subsection{A common model for all scales}
We realise the two ratios from \eqref{eq:picture} simultaneously.
On frequencies each multiplication by a ratio of growing integers
involves a choice of division on the circle. We pass to a quotient
for each ratio to remove the ambiguity. The role of \eqref{eq:gcd}
is to ensure that the two quotients together retain all the information
on the compact groups.

\begin{lemma}\label{lem:base}
There are compact systems \((X_1,T_1),(X_2,T_2)\) and continuous
surjective homomorphisms
\[
       \phi_i:X_1\times X_2\longrightarrow K_i
                        \qquad(0\le i\le r)
\]
such that \(\sigma_i\phi_i(x,u)\) depends only on \(x\) and is
independent of \(i\). For \(i<j\) we have
\begin{equation}\label{eq:realise}
       R^0_{ij}\big(\phi_i(z,w),\phi_j(z,0)\big)
                              =-\phi_i(T_1z,T_2w).
\end{equation}
\end{lemma}

\begin{proof}
Write \({}^*\R\) for real sequences modulo equality along \(\U\),
a field since a sequence nonzero along \(\U\) can be inverted there.
Write \({}^*\Z\) for the subring of integer sequences.
Each of \(\tau_1=-b/q,\tau_2=-e/d\) is transcendental in
\({}^*\R\) over \(\Q\). Indeed neither is constant along \(\U\),
since the first has irrational limit but rational values and the
second takes distinct values. A fixed nonzero polynomial has only
finitely many roots. For \(\tau=\tau_1\) or \(\tau_2\), consider
the \(\Q(t)\)-vector space, with \(t\) acting by \(\tau\),
\[
  V(\tau,N)={}^{*}\R\big/
    \Span_{\Q(\tau)}\big({}^{*}\Z\cup
                       \{\epsilon:|\epsilon|=O(1/N)\}\big).
\]
Put \(V_1=V(\tau_1,N_0)\) and \(V_{2,i}=V(\tau_2,N_i)\).
Using real lifts of frequency representatives define additive maps
on \(\widehat K_i=\Gamma_i/\B_{N_i}\) by
\[
        A_i[\xi]=[\xi/q^i]\in V_1,\qquad
        C_i[\xi]=[\xi]\in V_{2,i}.
\]

For \(A_i\), changing a lift by \(O(1/N_i)\) changes its scaled
value by \(O(1/N_0)\). Integer changes divided by \(q^i\) also
vanish since \(\gcd(b,q)=1\) gives
\(1/q^i=u+v(-b/q)^i\) with \(u,v\in{}^*\Z\) by B\'ezout.
Fixed rational changes are harmless by rational linearity.
Well-definedness of \(C_i\) is immediate. The same B\'ezout argument
with \(d,e\) shows that \(C_i\) kills \(\Delta\). All the \(A_i\)
agree on \(\Delta\), since for \(\xi=a/d\) the difference
\(\xi/q^i-\xi\) is an integer sequence divided by \(q^i\) by
\(q^i\equiv1\pmod d\).

\emph{Joint injectivity.}
Suppose \(A_i[\xi]=C_i[\xi]=0\). For some fixed nonzero homogeneous
integer forms \(P,Q\) we then have
\begin{equation}\label{eq:twoapprox}
 \begin{split}
   \|P(q,-b)\xi\|_\T&=O(q^{\deg P}/N_i),\\
   \|Q(d,-e)\xi\|_\T&=O(d^{\deg Q}/N_i).
 \end{split}
\end{equation}
Indeed express \(\xi/q^i\) as a finite linear combination of
integers and \(O(1/N_0)\) errors with coefficients in \(\Q(-b/q)\).
Clear rational function denominators and homogenise all terms to a
common degree with powers of \(q\). The multiplier on the left is
\(P(q,-b)\), and the coefficients on the right are integers of size
\(O(q^{\deg P})\). Multiply by \(q^i\) and use \(N_0=q^i N_i\).
The second estimate follows in the same way.

The two rational approximations to \(\xi\) in \eqref{eq:twoapprox}
have denominators dividing \(|P(q,-b)|\) and \(|Q(d,-e)|\).
The first error is \(O(1/N_i)\), since
\(P(1,-b/q)\to P(1,-\pi)\ne0\). The second is \(O(d^{\deg Q}/N_i)\),
since \(Q(d,-e)\) is eventually a nonzero integer. Both denominators
are bounded by fixed powers of \(q\), so the sum of the errors is
smaller than the reciprocal of their product. The rational points
therefore coincide modulo one, and \eqref{eq:gcd} bounds their common
reduced denominator. A fixed rational point works along \(\U\),
and the first error bound puts \([\xi]\) in \(\B_{N_i}\) before
passing to the quotient.

Take \(F_1\) to be the \(\Q(t)\)-span in \(V_1\) of the images of
all the \(A_i\), and \(F_2\) the corresponding span of the images of
the \(C_i\) in \(\bigoplus_i V_{2,i}\). These spaces are countable.
Set \(X_j=\widehat F_j\) with the usual operators. Dualising the
injections \((A_i,C_i)\) gives surjections \(\phi_i\) with the
asserted residue property.

For \eqref{eq:realise} take the division in \eqref{eq:division}
and the real lift \(\xi=d\theta\). In \(V_1\),
\[
 \begin{aligned}
 A_i[e\theta]+A_j[B_{ij}\theta]
 &=\left[\frac{e\theta}{q^i}
             +\frac{(bd-qe)\theta}{q^{i+1}}\right]\\
 &=\left[\frac bq\frac{\xi}{q^i}\right]=-t A_i[\xi] .
 \end{aligned}
\]
Also \(C_i[e\theta]=-tC_i[\xi]\), and the second input has zero
\(X_2\)-coordinate. These are exactly the dual identities required.
\end{proof}

\subsection{The last point on the fibre}
\begin{proof}[Proof of Theorem~\ref{thm:four} under \eqref{eq:coeff}--\eqref{eq:gcd}]
We must use the same \(a\) in the last two factors of
\eqref{eq:compactzero}. Adjoin to \(X_1\) an independent copy of
\(\widehat{\Q(t)}\) with its usual operator, letting all \(\phi_i\)
ignore it. Evaluation at \(1\) on this factor, with representative
in \([0,1)\), gives a uniform parameter \(a(x)\).
Choose Borel versions of the \(h_{i,c}\). On \(X_1\times X_2\)
use the single vector coloring
\[
 \chi^*(x,u)=
 \left(\min\{c:h_{i,c}(\phi_i(x,u),a(x))>0\}\right)_{0\le i\le r}.
\]
The minimum exists almost everywhere by the Haar marginals. Give
the exceptional Borel set a fixed default value in \([r]^{r+1}\).

Apply Theorem~\ref{thm:fibre}. The vector obtained in \eqref{eq:fibre}
has two equal entries, say color \(c\) at \(i<j\). Write
\(z=T_1^{-1}(x+y)\), \(w=T_2^{-1}(u+v)\). On the positive measure
event of that theorem put
\[
 \begin{gathered}
       x'=\phi_i(x,u),\qquad y'=\phi_i(y,v),\qquad
       k=\phi_i(z,w),\qquad l_0=\phi_j(z,0),\\
       a=a(z),\qquad \delta=\sigma_i k=\sigma_j l_0 .
 \end{gathered}
\]
Then \(h_{i,c}(k,a)>0\) almost everywhere on this event. We claim
that almost everywhere there we also have
\begin{equation}\label{eq:support}
         l_0\in\supp\big(h_{j,c}(l,a)\dd\mu_{j,\delta}(l)\big).
\end{equation}

For independent Haar \(z,w'\), the point \(\phi_j(z,w')\) is Haar,
independent of \(a(z)\), and its residue depends only on \(z\).
Conditionally on the residue \(\delta\) and on \(a(z)\), its law is
\(\mu_{j,\delta}\). Thus for almost every \(z\) and almost every
\(w'\) giving color \(c\) in position \(j\), this point lies in the
support in \eqref{eq:support}. Indeed a density is positive outside
its support only on a null set, and the support condition is measurable
by testing a countable basis of open sets. For the chosen vector,
\eqref{eq:fibre} gives a positive measure of such \(w'\) arbitrarily
close to zero. Continuity in \(w'\) and closedness of the support
prove \eqref{eq:support}. This argument never evaluates a chosen
version of a density at the point \(l_0\).

Before restriction \(x',y'\) are independent Haar points and each
auxiliary parameter is independent of its own point. By Fubini and
the definition of \(h_i\), we have \(h_i(x'),h_i(y')>0\) almost
everywhere on the event. Hence also
\begin{equation}\label{eq:positive}
                   (h_i*h_i)(x'+y')>0
\end{equation}
almost everywhere there. Indeed, the integral of \(h_i(x')h_i(y')\)
over the inverse image of the zero set of the convolution is zero
by the definition of convolution.

On the other hand, by Proposition~\ref{prop:zero} and \eqref{eq:coset},
for almost every \((k,a)\) with \(h_{i,c}(k,a)>0\) the continuous
nonnegative function
\[
        l\longmapsto(h_i*h_i)(-R^0_{ij}(k,l)),\qquad
                         l\in\sigma_j^{-1}(\sigma_i k),
\]
vanishes on the whole support in \eqref{eq:support}. The pair
\((k,a)\) has the requisite product Haar and uniform law before
restriction. But Lemma~\ref{lem:base} gives
\[
      -R^0_{ij}(k,l_0)=\phi_i(T_1z,T_2w)=x'+y' .
\]
This contradicts \eqref{eq:positive}. Together with
Lemma~\ref{lem:separate} and the digit coloring in the introduction,
this proves the assertion for the explicit sequence.
\end{proof}

\section{Smaller coefficients}\label{sec:small}

The factorial \(M_k\) in Section~\ref{sec:params} controlled all
prime divisors of \(Q(d,-e)\) at once. We can replace it by \(h=k!\)
and avoid the remaining primes by varying one integer over a short
interval.

\begin{prop}\label{prop:small}
Let \(\beta_h\) be given by \eqref{eq:beta}, \(L=\lfloor\pi d\rfloor\)
and \(1\le u\le k^2\). Set
\begin{equation}\label{eq:small}
              q=1+uhd,\qquad b=\beta_h+uh(L+u).
\end{equation}
None of the equations \eqref{eq:four} is partition regular. For
every fixed \(r\), a proportion tending to one of these choices of \(u\)
force a monochromatic solution in pairwise distinct positive integers
under every \(r\)-coloring. A single sequence as in
Theorem~\ref{thm:four} can be chosen by finite tests.
\end{prop}

\begin{proof}
Since \(k^2\le h\) for \(k\ge4\), we have \(q<d^2\) and
\[
 \left|\frac bq-\pi\right|=
 \frac{|\beta_h-\pi+uh(L-\pi d+u)|}{1+uhd}
                         \le\frac{k^2+1}{d}.
\]
Thus \(3q<b<4q\), and the digit coloring applies. The largest
coefficient is \(bd-qe<5d^3\).

For a nonzero integer of size at most \(d^{O(1)}\), the set
\(\mathcal S\) of its prime divisors greater than \(k\) has size
\(O(k)\) since \(\log d=O(k\log k)\). Uniformly for such sets,
\begin{equation}\label{eq:primes}
       \sum_{p\in\mathcal S}\left(\frac1p+\frac1{k^2}\right)=o(1).
\end{equation}
Indeed, for fixed \(A>1\) there are \(o(k)\) primes in \((k,Ak]\).
Cover the interval by finitely many dyadic intervals \((n,2n]\)
and use that the product of their primes divides
\(\binom{2n}{n}\le4^n\) on each. The contribution from \(p>Ak\)
is \(O(1/A)+O(1/k)\). Let \(A\) tend to infinity.

Fix a finite list of nonzero homogeneous integer forms including
\(X,Y\). For large \(k\) the product \(W\) of their values at
\((d,-e)\) is nonzero and has size \(d^{O(1)}\). Consider also
\[
                J=1+hd(d\beta_h-L)\equiv hd^2 b\pmod q ,
\]
using \(uhd\equiv-1\pmod q\). Thus \(\gcd(b,q)\mid J\), where \(J\)
is independent of \(u\) and nonzero since \(J\equiv1\pmod h\).

For each prime \(p>k\) dividing \(WJ\), exclude \(u\) with
\(p\mid P(q,-b)\) for some form on the list. Only boundedly many
residue classes are excluded. Indeed \(q\) is a nonzero polynomial
in \(u\) of degree at most one and \(b\) has degree two since
\(p\nmid h\). Thus \(-b/q\) is a nonconstant rational function
over \(\F_p\). For large \(k\), \(P(1,t)\) is nonzero modulo \(p\),
so \(P(q,-b)\) is a nonzero polynomial of degree at most \(2\deg P\)
in \(u\). Each excluded class costs at most \(1/p+1/k^2\) in
proportion, so \eqref{eq:primes} applied to \(WJ\) gives total
cost \(o(1)\).

All primes at most \(k\) divide \(h\). Modulo \(h\) we have
\(q\equiv1,\ b\equiv\beta_h,\ e\equiv-1\).
The surviving choices satisfy \(\gcd(q,b)=\gcd(e,bq)=1\),
using the coordinate forms for the large primes. For every
\(P,Q\) on the list, \(\gcd(P(q,-b),Q(d,-e))\) has no prime
divisor above \(k\). Its size is bounded independently of \(k\)
by the proof of Lemma~\ref{lem:separate} with \(H=h\), so it
divides \(h\) eventually.

If the proportion assertion failed for some fixed \(r\), a positive
proportion of failures would occur along a subsequence. Exhaust
the forms by increasing finite lists. At step \(m\), take a strictly
later \(k\) and a failing \(u\) passing the tests above for list \(m\).
In particular require the stated divisibilities by \(h\) on that list.
The resulting sequence satisfies \eqref{eq:coeff}--\eqref{eq:gcd}
for every fixed pair of forms, by the same bound on the part
supported on primes dividing \(h\). This contradicts
Section~\ref{sec:finish}.

For a deterministic choice use as list \(m\) all nonzero homogeneous
forms of degree and coefficient magnitudes at most \(m\).
Maximise \(m\le k\) over choices of \(u\) subject to the
coprimalities in \eqref{eq:coeff} and
\[
                  \gcd(P(q,-b),Q(d,-e))\mid h
\]
for every pair on that list. Break ties by taking the least \(u\),
and use \(u=1\) if no positive \(m\) works. Every fixed list is
feasible eventually, so \(m\to\infty\). As before this implies
\eqref{eq:gcd} and completes the proof of Theorem~\ref{thm:four}.
\end{proof}

\Needspace{28\baselineskip}

\end{document}